\documentclass[12pt,oneside,openany]{report}
\usepackage[paperwidth=6.45in,paperheight=9.5in,margin=.85in,headheight=16pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor,microtype,fancyhdr}
\definecolor{ink}{HTML}{15485A}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true,
pdfauthor={David Ganz},pdftitle={Complex Tensor Border Rank Is NP-Hard}]{hyperref}
\renewcommand{\chaptermark}[1]{\markboth{Chapter \thechapter}{}}
\makeatletter
\def\@makechapterhead#1{\vspace*{4pt}{\parindent\z@\raggedright\normalfont
  \large\sffamily\bfseries\color{ink}\@chapapp\space\thechapter\par\nobreak\vskip 6pt
  \interlinepenalty\@M\huge #1\par\nobreak\vskip 20pt}}
\def\@makeschapterhead#1{\vspace*{4pt}{\parindent\z@\raggedright\normalfont
  \interlinepenalty\@M\sffamily\bfseries\color{ink}\huge #1\par\nobreak\vskip 20pt}}
\renewcommand\section{\@startsection{section}{1}{\z@}%
  {-3.2ex \@plus -1ex \@minus -.2ex}%
  {1.9ex \@plus.2ex}%
  {\normalfont\large\sffamily\bfseries\color{ink}\raggedright\hyphenpenalty=10000}}
\makeatother
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}[chapter]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}

\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\FF}{\mathbb F}
\newcommand{\kk}{\Bbbk}
\newcommand{\cO}{\mathcal O}

\newcommand{\cB}{\mathcal B}
\newcommand{\cK}{\mathcal K}

\newcommand{\one}{\mathbf 1}
\newcommand{\trp}{^{\mathsf T}}
\newcommand{\br}{\underline{\mathrm R}}
\newcommand{\rankt}{\mathrm R}
\newcommand{\crk}{\mathrm{cR}}
\newcommand{\bcr}{\underline{\mathrm{cR}}}
\newcommand{\NP}{\mathsf{NP}}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\sharpP}{\#\mathsf{P}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\,#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\Seg}{Seg}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\Gr}{Gr}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\dist}{dist}

\newcommand{\nn}[1]{\lVert #1\rVert_\infty}
\newcommand{\bmat}[1]{B(#1)}
\newcommand{\titletext}{Complex Tensor Border Rank Is NP-Hard}
\title{\titletext}
\author{David Ganz}
\date{}
\begin{document}
\thispagestyle{empty}
\noindent{\large\sffamily\color{ink}COMPUTATIONAL COMPLEXITY}\par
\vspace{2.2em}
{\raggedright\huge\sffamily\bfseries\color{ink}\titletext\par}
\vspace{1.6em}
\noindent{\large David Ganz}\par
\vspace{2.4em}
\noindent\textbf{Abstract}\par\smallskip
\begingroup\small
\noindent
Deciding whether a three-way tensor has complex border rank at most a given integer is NP-hard under deterministic polynomial-time many-one reductions. The input can be a zero-one tensor with linearly independent symmetric matrix slices, and the threshold can equal their number. In the yes case the tensor has an exact rational decomposition at the threshold. In the no case even its complex border cactus rank exceeds the threshold.

We reduce graph three-colorability to a question about a linear section of the rank-one matrices. A selector makes one coloring supply a basis. In the opposite direction we compute the Hilbert function of the ideal of restricted minors before saturation in degree one more than the number of graph vertices. The computation counts all the points of the section and rules out limiting decompositions. A second proof controls collisions directly. It gives an inverse-polynomial distance bound and recovers a coloring from any sufficiently accurate list of summands.

Counting the points is \#P-hard even with an optimal decomposition supplied. We give a conditional consequence for separating equations of the unit-tensor orbit closure and prove hardness over the algebraic closure of each fixed prime field with input in the prime field.
\par\endgroup
\vfill
\clearpage
\begingroup\linespread{1.02}\selectfont\tableofcontents\clearpage\endgroup
\chapter{The decision problem}\label{intro}

A list of $r$ independent matrices determines an $r$-plane. To decide if the corresponding tensor has rank $r$, one can ask whether the plane has a basis of rank-one matrices. To decide if it has border rank $r$, one must also allow the plane to move. A basis may then disappear into a single point.

We construct planes where this distinction can be controlled. The plane records a graph. Most rank-one points in it are present for every graph and are easy to describe. They span a subspace of known codimension. The remaining points, if any, encode colorings. The essential property is that \emph{one} coloring fills the entire missing space, whereas in its absence there are too few points even when collisions are allowed.

H{\aa}stad's hardness theorem concerns exact tensor rank \cite{Hastad}. The closure problem is posed separately in \cite[Section 1]{BILPS} and \cite{IPAM,Simons}. We give a reduction for that problem in the ordinary bit model. The proof produces a stronger pair of alternatives than membership alone. Positive instances have short rational decompositions, and negative instances stay separated even from limits of spans of finite schemes.

\section{Statement and conventions}

Let $T\in A\otimes B\otimes C$ over a field $K$, with bases fixed when coordinates are needed. Write $\rankt_K(T)$ for the minimum number of terms in
\[
             T=\sum_{j=1}^s x_j\otimes y_j\otimes z_j .
\]
The zero tensor has rank zero. Over an algebraically closed field let $\cB_s$ be the Zariski closure of the image of this sum map. The least $s$ with $T\in\cB_s$ is its border rank $\br_K(T)$. We omit $K$ when it is $\CC$. The three factors vary independently, even when some coordinates of $T$ are invariant under a permutation.

An $N\times N\times r$ array is a list $T_1,\ldots,T_r$ of matrices. The third flattening is contraction $C^*\to A\otimes B$, given in coordinates by $\alpha\mapsto\sum_i\alpha_iT_i$. Its image is the slice space. Each summand contributes at most one to the flattening rank. The same lower bound on border rank holds since bounded matrix rank is cut out by minors.

\begin{thm}[Binary input]\label{main}
Given an explicitly listed zero-one three-way array $T$ and a positive integer $r$, deciding $\br_{\CC}(T)\le r$ is $\NP$-hard. This holds for format $N\times N\times r$ with $r$ independent symmetric slices. The reduction is deterministic and polynomial-time, and has the following alternatives.
\begin{enumerate}
\item If the graph is three-colorable, then $\rankt_{\QQ}(T)=r$. One can take $x_j=y_j\in\{0,1\}^N$.
\item Otherwise $\br_{\CC}(T)>r$, allowing arbitrary complex simple tensors in the approximating sums.
\end{enumerate}
For a simple graph with $m\ge1$ vertices and $b$ edges the construction has
\[
         N=8m+3,\qquad r=32m^2+4m+3-6b .
\]
There are fewer than $8N^2$ nonzero entries.
\end{thm}

The computational model is the ordinary bit model. The input bits specify coefficients in characteristic zero. The threshold varies with the array. No bound on the precision of a limiting decomposition enters the decision question. Hardness also holds with an omitted threshold if the convention is to use the rank of the third flattening. Gaussian elimination computes that integer in polynomial bit time on these inputs.

\begin{cor}\label{real}
The same map proves hardness for ordinary rank over $\QQ,\RR,\CC$, for real Euclidean border rank, and for the partially symmetric rank and corresponding border rank over $\CC$ that require equal first and second factors.
\end{cor}
\begin{proof}
The yes decomposition works throughout. The permitted sums are unrestricted complex sums after forgetting the additional conditions. Their Zariski closures are contained in $\cB_r$, and every equation of $\cB_r$ also holds on their Euclidean limits.
\end{proof}

\section{Further results}

We record consequences in the same normalization. The distance is measured in the ambient tensor space, with all entries free to vary.

\begin{thm}[Separation and recovery]\label{intro-gap}
For the tensors of Theorem~\ref{main} put
\[
              \delta=(10^5N^4)^{-1}.
\]
On a no instance the max-entry distance to $\cB_r$ is at least $\delta$, and the Frobenius distance divided by $\|T\|_F$ is at least $(4\cdot10^5N^5)^{-1}$. From any list of at most $r$ complex simple tensors whose sum is within max-entry error $\delta$ of $T$, a coloring can be recovered. Recovery takes polynomial bit time for explicitly given rational real and imaginary parts, measured in the combined input length.
\end{thm}

\begin{thm}[Finite schemes and other fields]\label{intro-ext}
Theorem~\ref{main} remains true if the no conclusion is strengthened to $\bcr_{\CC}(T)>r$, where $\bcr$ denotes border cactus rank for the three-factor Segre. The distance bounds of Theorem~\ref{intro-gap} hold for this larger closed set as well.

For every fixed prime $p$, thresholding border rank, cactus rank or border cactus rank over $\overline{\FF}_p$ is $\NP$-hard on arrays over $\FF_p$. The latter construction also has independent symmetric slices and uses their number as threshold.
\end{thm}

The field assertion uses a different section. Its yes decomposition is over the algebraic closure. The zero-one property in Theorem~\ref{main} concerns the characteristic-zero construction.

Two further applications concern exact counting and the complexity of equations. Chapter~\ref{count} shows that computing the Hilbert function used in the proof is $\sharpP$-hard even for a family in which its value counts a reduced finite set. Chapter~\ref{equations} treats the orbit closure of the diagonal tensor. Under a complexity assumption we obtain outside points at inverse-polynomial relative distance for which \emph{all} separating rational equations require long circuit descriptions.

\section{Where the difficulty lies}

The exact-rank argument alone would prove very little about limits. Consider the matrices
\[
        H=\begin{pmatrix}1&0\\0&0\end{pmatrix},
        \qquad J=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
The determinant of $sH+tJ$ is $-t^2$. There is just one projective rank-one point. The tensor with slices $H,J$ cannot have rank two, since its slice space would then have two independent rank-one elements. Yet put $u_\epsilon=(1,\epsilon)\trp$. For $\epsilon\ne0$ the slices
\[
          H,\qquad (u_\epsilon u_\epsilon\trp-H)/\epsilon
\]
are in the span of two rank-one matrices. They converge to $H,J$. Counting points without multiplicity would have given the wrong answer. The graded ring $\CC[s,t]/(t^2)$ has dimension two in each positive degree. This is the small example behind the polynomial test.

There is a second danger. A scheme with many points can still lie in a proper subspace. Thus finding even a large number of encodings of a witness need not give a rank decomposition. Our construction addresses this problem before forming a single matrix. It uses two copies of the coloring instance and allows the inactive copy to vary. Taking differences of solutions then gives a prescribed basis.

\section{Reading the proof}

Chapters~\ref{test}--\ref{descent} give a self-contained proof of Theorem~\ref{main} from the classical hardness of graph three-colorability \cite{GJS}. In particular the proof in those chapters requires no results about Hilbert schemes, compactifications or complexity class separations. Chapter~\ref{collision} gives a second argument for the limiting step. Chapters~\ref{schemes}--\ref{recover} prove the assertions about schemes, distance and witnesses. The remaining chapters give extensions, examples and the comparison with earlier work. Later applications can be read independently of one another.

\chapter{A closed test on slices}\label{test}

\section{The ring before saturation}

For this chapter let $\kk$ be algebraically closed. Fix a list of $r$ matrices of the same rectangular format $a_1\times a_2$. We use the slice variables $t=(t_1,\ldots,t_r)$ and write
\[
 X_T(t)=\sum_{i=1}^r t_iT_i,\qquad
 I_T=I_2(X_T)\subset \kk[t_1,\ldots,t_r],
\]
where $I_2$ is the ideal generated by all two-rowed minors. Give each $t_i$ degree one and set
\[
       Q_T=\kk[t]/I_T,\qquad h_T(d)=\dim_\kk (Q_T)_d .
\]
For independent slices this ring depends up to graded isomorphism only on their span $W$. Indeed a basis change just makes an invertible linear substitution in $t$. We will sometimes write $h_W$.

The defining ideal here is the actual ideal of minors after linear substitution. All its generators are homogeneous quadrics, some possibly zero. Its positive-degree pieces can retain information that is lost on passing to the set of projective zeros. Even replacing the ideal by its saturation requires care in a fixed degree.

\begin{prop}[Polynomial test]\label{testprop}
For any $T\in\kk^{a_1}\otimes\kk^{a_2}\otimes\kk^r$,
\[
     \br_{\kk}(T)\le r\quad\Longrightarrow\quad
                    h_T(d)\ge r\quad(d\ge1).
\]
For each fixed $d$ the condition on the right is Zariski closed in the entries of $T$. It holds also on the Euclidean closure of the rank-at-most-$r$ locus over $\CC$.
\end{prop}

\begin{proof}
First suppose that
\[
          X_T(t)=\sum_{i=1}^r \ell_i(t) x_i y_i\trp
\]
with independent linear forms $\ell_i$. Take $w_j\in\kk^r$ with $\ell_i(w_j)=\delta_{ij}$. Evaluation at any $w_j$ kills every generator of $I_T$, since the matrix there has rank at most one. Thus evaluation on these vectors defines a linear map
\[
                 (Q_T)_d\longrightarrow\kk^r .
\]
The classes of $\ell_i^d$ map to the coordinate vectors for $d\ge1$. Surjectivity gives the inequality. A zero factor $x_i$ or $y_i$ causes no problem.

For $d=1$ the dimension is always $r$. For $d\ge2$ let $D_d=\binom{r+d-1}{d}$. Index the columns of a matrix $\mathcal M_d(T)$ by all monomials of degree $d$ in $t$. Its rows are the coefficient vectors of the polynomials
\[
        t^\alpha F(t),\qquad |\alpha|=d-2,
        \qquad F\text{ a two-rowed minor of } X_T .
\]
Since the listed $F$ generate $I_T$, their multiples span exactly its degree-$d$ piece. Hence
\begin{equation}\label{mac}
          h_T(d)=D_d-\rk\mathcal M_d(T).
\end{equation}
The entries of $\mathcal M_d(T)$ are polynomials in the entries of $T$. The vanishing of its minors of size $D_d-r+1$ is precisely the required closed condition. When the size exceeds the number of rows there is no condition to impose.

Now take any sum of at most $r$ simple tensors, padding with zero terms. Add $\epsilon t_i$ to $\ell_i$ for each $i$. The new coefficient matrix has determinant monic of degree $r$ in $\epsilon$, so the forms are independent off a finite set. The polynomial equations just obtained hold for infinitely many values and therefore at zero. This proves the condition on the whole image of the sum map. Closedness gives the assertion about its closure in either indicated topology.
\end{proof}

\section{Why the dimension of the last factor matters}

The vectors $w_j$ in the proof allow each summand to be examined separately. This is where equality between the number of allowed terms and the number of slice variables enters. If one allowed more summands than variables, the evaluation argument could fail even for an exact decomposition. With more variables than terms, even the zero matrices coming from the kernel of the slice map would contribute projective solutions. We choose the format to put the test exactly at the flattening lower bound.

Suppose henceforth that the slices are independent. Every linear functional on $W$ extends to the full matrix space by extending a basis. Consequently the entries of $X_T$ span $\kk[t]_1$. In particular every element of $(Q_T)_d$ is a linear combination of products of $d$ entries. This observation permits a computation without a choice of monomial order in the original variables.

\begin{lem}[Change of coordinates]\label{coordinate}
Let $S$ be the vector space of matrices and let $I_2$ now denote the generic minor ideal in $\Sym(S^*)$. For independent slices,
\[
       Q_T\simeq \Sym(S^*)/\big(I_2+(W^\perp)\big).
\]
Here $(W^\perp)$ is generated by the linear forms annihilating $W$.
\end{lem}
\begin{proof}
Restriction of polynomial functions to $W$ is surjective and has kernel $(W^\perp)$ by a basis extension. The images of the generic minors are precisely the minors used to define $I_T$.
\end{proof}

\section{Size of the test}

A violation of the inequality in Proposition~\ref{testprop} produces a single separating equation. For some choice of rows and columns the corresponding minor of size $D_d-r+1$ is nonzero at the given tensor and zero on $\cB_r$. Its degree in the array entries is $2(D_d-r+1)$, since every entry of the coefficient matrix is homogeneous quadratic in the array entries.

This degree is distinct from $d$. Even for $d$ linear in the graph order the coefficient matrix may have superpolynomial width. The reduction constructs only $T$ and $r$. We shall prove the required rank statement about $\mathcal M_d(T)$ by computing the quotient on paper. Computing a large determinant is never a step of the reduction.

\chapter{Making one witness span}\label{selector}

\section{The compatibility graph}

Let $G$ be a simple graph on the explicitly listed vertices $1,\ldots,m$ with $b$ edges. Assume $m\ge1$. Adding an isolated vertex, if necessary, preserves three-colorability. We use colors $1,2,3$ and the extra symbol $*$.

Construct a multipartite graph $A_G=(V,E)$ with $k=2m+1$ parts. In copy $a\in\{1,2\}$ the part indexed by $i$ is
\[
 P_{a,i}=\{(a,i,*),(a,i,1),(a,i,2),(a,i,3)\}.
\]
The last part is $P_\sigma=\{\sigma_1,\sigma_2\}$. A clique of size $k$ will be called full. No pair from one part is an edge. Between different parts use the following rules.
\begin{enumerate}
\item Within one copy, forbid exactly the equal genuine colors at endpoints of an edge of $G$.
\item Between the two copies allow all pairs.
\item Join $\sigma_a$ to every ordinary vertex except the symbols $*$ in copy $a$.
\end{enumerate}
The copy singled out by the selector in a full clique is called active. In the inactive copy the dummy is compatible with every choice from the other ordinary parts.

\begin{lem}\label{params}
Writing $a_0=|V|$ and $e=|E|$, one has
\[
       a_0=8m+2,\qquad e=32m^2-2m-6b .
\]
Full cliques exist exactly when $G$ is three-colorable.
\end{lem}
\begin{proof}
Within the copies the edge count is $2(16\binom m2-3b)$. The join contributes $16m^2$ and the selectors contribute $2(8m-m)$. These sum to the claimed expression. Each full clique meets every part once. Its active copy gives a genuine proper coloring. A proper coloring extends using either selector and only dummies in the inactive copy.
\end{proof}

\section{The space of possible indicators}

Write $\mathcal P$ for the list of parts. Over any field $K$ put
\[
 U=\left\{q\in K^V:
     \sum_{i\in P}q_i=\sum_{i\in P'}q_i
                        \quad(P,P'\in\mathcal P)\right\}.
\]
Let $\lambda(q)$ denote this common sum. For any set $S\subset V$, write $\chi_S$ for its indicator. A transversal selects one vertex in each part, with no requirement that its pairs be edges.

Choose a reference symbol $\rho_P$ in each part. Let $R$ be the reference transversal. For $i\in P\setminus\{\rho_P\}$ put
\[
            R_i=(R\setminus\{\rho_P\})\cup\{i\}.
\]
The indicators of $R$ and the $R_i$ form a zero-one basis of $U$. Indeed $\chi_{R_i}-\chi_R$ is the coordinate difference within that part. Such differences form a basis for the kernel of $\lambda$, and $\lambda(\chi_R)=1$. Thus
\begin{equation}\label{usize}
            u=\dim U=a_0-k+1=6m+2 .
\end{equation}
The explicit coordinates of a vector $q\in U$ in this basis are
\begin{equation}\label{referencebasis}
     \beta_i=q_i\quad (i\notin R),\qquad
     \beta_R=\lambda(q)-\sum_{i\notin R}q_i .
\end{equation}
These formulas work integrally.

\begin{lem}[Basis from one coloring]\label{span}
A single proper coloring of $G$ yields $u$ full cliques whose indicators form a basis of $U$ over every field. Over $\ZZ$ the same list is a basis of the lattice of integral vectors having equal sums on the parts.
\end{lem}
\begin{proof}
Form two baseline cliques $C_1,C_2$. In $C_a$ select $\sigma_a$, put the coloring in copy $a$, and use dummies elsewhere. For each ordinary part choose the baseline in which that part is inactive. Include three more cliques obtained from that baseline by replacing its dummy in this part by one of the three genuine colors. These are cliques since no other genuine color occurs in the inactive copy. There are $2+6m$ cliques in the resulting list.

Given $q\in U$, subtract $q_{\sigma_1}\chi_{C_1}+q_{\sigma_2}\chi_{C_2}$. The selector coordinates vanish and the ordinary part sums are all zero. In an ordinary part each genuine coordinate of the remainder is the coefficient of the difference of that coordinate vector and the dummy vector. The difference is the indicator of a changed clique minus its baseline indicator. This expresses $q$ using the list, with no division. The dimension count gives independence over every field. The formula gives the integral assertion as well.
\end{proof}

\section{Why a second copy is useful}

For comparison, the color choices for a triangle are the six permutation matrices of size three. All their row sums agree, but so do all their column sums. Having required only equal row sums, we obtain a space of dimension seven. Imposing equality of the column sums reduces the dimension over $\QQ$ to five. In particular a construction requiring the proper colorings of this graph to span the first space could reject a yes instance. Adding dummy coordinates while requiring all of them to be absent in every solution would cause the same problem.

The construction above assigns different roles to the two copies. One enforces correctness, the other supplies all directions within its parts. Swapping roles also supplies the missing selector direction. The number of solutions of the original graph plays no role in the proof.

\section{A formulation for pairwise constraints}\label{csp}
The argument will also be used with more than one dummy symbol. We give the general statement here. Start with $m$ variables, each with an explicitly listed nonempty domain $D_i$, and a set of allowed pairs for each pair of distinct variables. Relations that are absent can be taken to allow all pairs. Restrictions on a single variable can first be incorporated into its domain.

In each copy give variable $i$ the disjoint union of $D_i$ with a nonempty set of dummy symbols. Keep the allowed pairs on genuine symbols, allow any pair using a dummy across different parts, and keep the join and selector rules above. In particular an active selector excludes \emph{every} dummy in its copy.

\begin{prop}\label{generalspan}
For this graph a full clique gives a satisfying assignment. From any satisfying assignment one obtains an integral basis of $U$ consisting of full-clique indicators. The number of basis elements is $|V|-k+1$.
\end{prop}
\begin{proof}
Choose one distinguished dummy per ordinary part for the two baselines. In the inactive copy change that symbol in one part at a time to every other symbol of the part, including the other dummies. Each such change is allowed. The proof of Lemma~\ref{span} now uses differences to the distinguished dummy and is unchanged in every coordinate. Reading the active copy gives the converse.
\end{proof}

\begin{ex}[Local assignments]
For a Boolean formula in conjunctive normal form with clauses of width at most three, one may take a variable of the pairwise system for each clause. Its domain is the set of assignments to the distinct Boolean variables of the clause that satisfy that clause. Two choices are compatible when they agree on common variables. A consistent selection glues to an assignment on the variables appearing in the formula, since any two clauses containing a particular variable agree on its value. Variables occurring nowhere can be filled arbitrarily. Conversely a satisfying assignment restricts to a selection. The domains have at most eight elements, so the list of pair relations is polynomial in the formula size. An empty domain is detected directly and can be sent to a fixed no instance.

This gives another concrete input to Proposition~\ref{generalspan}. In particular one satisfying assignment again suffices even if the local domains contain many values that occur in no global solution. Every such value can still be selected in a single inactive part.
\end{ex}

\chapter{The binary array}\label{slices}

\section{Defining the section}

Index rows and columns by $\{0\}\sqcup V$, so $N=a_0+1$. In this chapter work over $\QQ$ or $\CC$. In a symmetric matrix $M$ put
\begin{equation}\label{entries}
 \begin{aligned}
 M_{00}&=c,\\
 M_{0i}=M_{i0}=M_{ii}&=u_i &&(i\in V),\\
 M_{ij}=M_{ji}&=v_{ij} &&(\{i,j\}\in E).
 \end{aligned}
\end{equation}
All other entries are zero. The $v_{ij}$ are indexed by unordered edges, so $v_{ij}=v_{ji}$ when both orders occur in a sum. Define
\begin{equation}\label{qeq}
         q_i=u_i-\sum_{j\sim i}v_{ij}.
\end{equation}
The last condition on $M$ is $q\in U$. Denote this linear space of matrices by $W$.

The map
\[
       W\longrightarrow K\oplus K^E\oplus U,\qquad
                     M\longmapsto(c,v,q)
\]
is an isomorphism. To invert it add the incident edge sums back to $q$ and use \eqref{entries}. In particular $c$ is completely free. Write
\[
             r=1+e+u,\qquad g=k-2 .
\]
The letter $u$ without a subscript denotes the dimension in \eqref{usize}. The numbers $u_i$ denote entries.

For $S\subset V$ write $z(S)=(1,\chi_S)\trp$ in column notation and put
\[
                    \bmat S=z(S)z(S)\trp .
\]
For any clique $S$, evaluation of \eqref{qeq} on this matrix gives
\begin{equation}\label{qclique}
              q(\bmat S)=(2-|S|)\chi_S .
\end{equation}
Each selected vertex has $|S|-1$ selected neighbors. A pair of selected vertices therefore contributes to the edge coordinates without contributing to $q$ when $S$ is precisely that pair. This explains the subtraction in \eqref{qeq}.

\section{An explicit basis requiring no coloring}

For a transversal $F$ let $D(F)$ denote the matrix with $c=0$, $v=0$, $q=\chi_F$. Its only nonzero entries are at $(0,i),(i,0),(i,i)$ for $i\in F$, each equal to one. Use the following slices, in any fixed computable order.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Slice & Number & Ones per slice\\
\midrule
$\bmat{\varnothing}$ & $1$ & $1$\\
$\bmat{\{i,j\}}$ for $\{i,j\}\in E$ & $e$ & $9$\\
$D(R)$ and $D(R_i)$ for $i\notin R$ & $u$ & $3k$\\
\bottomrule
\end{tabular}
\end{center}
Even if $F$ contains a forbidden pair the matrix $D(F)$ is legal, since every off-diagonal entry on $V\times V$ is zero.

\begin{lem}\label{basis}
These slices form a basis of $W$. In fact their integral span is the full lattice of integral matrices in $W$.
\end{lem}
\begin{proof}
For each edge read its coefficient in the corresponding off-diagonal position. Subtracting these edge squares does not change $q$ by \eqref{qclique}. The coefficient for $\bmat{\varnothing}$ must be $c-\sum_E v_{ij}$. The remaining coefficients are exactly \eqref{referencebasis}. They are unique, and integral for integral input.
\end{proof}

Let $T$ be the tensor with this list of slices. The formulas for $N$ and $r$ in Theorem~\ref{main} follow from Lemma~\ref{params} and \eqref{usize}. The number of ones is
\begin{equation}\label{ones}
            1+9e+3ku<8N^2
\end{equation}
since $e\le\binom{N-1}{2}$ and $k,u\le N$. The entire dense tensor has $N^2r=O(m^4)$ entries. The construction requires just graph adjacency tests and writing the prescribed bits. In particular, no test for the existence of a coloring is part of the map.

\section{All rank-one points}

\begin{prop}\label{points}
Every projective rank-one matrix in $W$ has a unique representative with $M_{00}=1$. The list of these representatives consists precisely of the squares $\bmat S$ with $S$ empty, an edge or a full clique.
\end{prop}
\begin{proof}
A nonzero symmetric rank-one matrix $xy\trp$ has proportional factors, since its row and column lines agree after transposition. If $M_{00}=0$, the factor at coordinate zero vanishes and hence row zero vanishes. The diagonal then vanishes, forcing every coordinate of the common factor to vanish. This is impossible.

Set $M_{00}=1$. The pivot minors give $M_{ij}=M_{i0}M_{0j}$. Symmetry and the diagonal conditions yield $u_i^2=u_i$. Thus $u_i$ is zero or one, and the nonedge equations force the support $S$ to be a clique. Formula~\eqref{qclique} applies. If $S$ is nonempty and misses a part, the sum in a part meeting $S$ is $2-|S|$ and the sum in the missed part is zero. This forces $|S|=2$ in characteristic zero. The empty set, every edge and every full clique do satisfy all the equations. Distinct sets have different zeroth columns.
\end{proof}

\section{Exact rank in the yes case}

The projection $M\mapsto q$ has kernel spanned freely by the empty square and the $e$ edge squares. On the full cliques it takes the value $-g\chi_S$. Here $g=2m-1$ is positive. By Lemma~\ref{span}, if a coloring exists, $u$ such values form a basis of the quotient over $\QQ$. Together the squares give $r$ rational rank-one matrices forming a basis of $W$.

To spell out the tensor identity, let the chosen squares be $B_j=z_jz_j\trp$ and write $T_i=\sum_j a_{ji}B_j$. If $f_i$ denotes basis vector $i$ of the third factor, then
\[
 T=\sum_{i=1}^r T_i\otimes f_i
   =\sum_{j=1}^r z_j\otimes z_j\otimes
                            \left(\sum_{i=1}^r a_{ji}f_i\right).
\]
The flattening rank is $r$ by Lemma~\ref{basis}, so this proves equality. It also identifies the only step needing the scalar $g$ to be invertible in this direction.

If a coloring does not exist, Proposition~\ref{points} leaves $1+e$ points. This already rules out exact rank $r$. We next prove that no limiting sum of $r$ terms can give the tensor.

\chapter{The Hilbert function by supports}\label{descent}

The calculation works for any $k$-partite graph with nonempty parts, provided $k\ge3$, using the slice basis of Chapter~\ref{slices}. Let $\mathcal F$ denote the set of full cliques. The following formula includes the yes case.

\begin{thm}[Stable value in a specified degree]\label{hf}
Over a field of characteristic zero, for
\[
             d\ge d_0=1+\left\lceil (k-1)/2\right\rceil
\]
one has
\begin{equation}\label{hfexact}
                     h_T(d)=1+e+|\mathcal F| .
\end{equation}
In those degrees evaluation at the normalized points of Proposition~\ref{points} is an isomorphism onto the space of all functions on that set.
\end{thm}

\section{Pairing the labels}

Use $M=X_T(t)$ and work throughout in $Q_T$. Every product of $d$ entries can be displayed as a list of $2d$ labels in $\{0\}\sqcup V$ paired into $d$ pairs. Symmetry permits reversing any pair. The minor relations permit switching partners by
\begin{equation}\label{repair}
                     M_{ab}M_{cd}=M_{ad}M_{cb}.
\end{equation}
When indices coincide the identity still holds, possibly just by commutativity. To form any specified pair, orient the two pairs containing its occurrences and apply \eqref{repair}. Keep that pair fixed and continue on the remaining occurrences. Induction proves that every pairing gives the same class.

If distinct nonzero labels $i,j$ are nonadjacent, pairing them gives zero. If a nonzero label $i$ occurs twice, form the pair $(i,i)$ and replace it by $(0,i)$ using the diagonal equation. This decreases the number of nonzero occurrences by one and keeps their set unchanged. Repetition leaves each nonzero label present once. In particular no division by $M_{00}$ occurs.

For a clique $S$ with $|S|\le 2d$ let $P_d(S)$ be the class of any pairing of the elements of $S$ together with $2d-|S|$ zeros. Include the empty set. In degree zero set $P_0(\varnothing)=1$. The preceding argument and the spanning observation after Proposition~\ref{testprop} show that the $P_d(S)$ span $(Q_T)_d$. They satisfy
\[
 P_i(S)P_j(H)=
 \begin{cases}
 P_{i+j}(S\cup H)&\text{if }S\cup H\text{ is a clique},\\
 0&\text{otherwise}.
 \end{cases}
\]
This identity only concerns representatives that exist in the indicated degrees.

\section{The triangular relation}

Suppose $S$ is a nonempty clique of size $s<k$. For $d\ge d_0$ it fits already in degree $d-1$ since $s\le k-1\le 2d-2$. Choose a part $P$ meeting $S$ and a part $P'$ missing it. The identity
\begin{equation}\label{triangle}
  P_{d-1}(S)
  \left(\sum_{i\in P}q_i-\sum_{i\in P'}q_i\right)=0
\end{equation}
holds because the expression in parentheses vanishes identically on $W$.

We inspect every way to leave the support unchanged. An entry $u_i$ does so exactly when $i\in S$, and $v_{ij}$ does so exactly when both endpoints belong to $S$. The unique vertex of $P\cap S$ supplies one positive term and $s-1$ negative terms. The part $P'$ supplies none. Every other nonzero contribution has support properly containing $S$. Thus \eqref{triangle} reads
\begin{equation}\label{recursion}
  (2-s)P_d(S)+\sum_{H\supsetneq S} a_{S,H}P_d(H)=0 ,
\end{equation}
where the sum is over cliques. We use only that those supports strictly increase. The identity does not presume that any representatives are independent.

Descend from size $k-1$ to size one. At each size other than two solve \eqref{recursion} for $P_d(S)$. Leave all edge representatives, all full representatives and the empty representative untouched. Every class is thereby expressed in their span. This proves the upper bound in \eqref{hfexact}.

\section{Independence by evaluation}

Given $H$ empty, an edge or full, take the unique slice coordinate vector of the matrix $\bmat H$ in the basis of Lemma~\ref{basis}. Its evaluation kills $I_T$. Evaluating $P_d(S)$ there gives
\[
                 P_d(S)(\bmat H)=\one_{\{S\subseteq H\}} .
\]
Indeed each nonzero label in $S$ must be selected and the zeroth coordinate is one. Arrange the surviving sets in nondecreasing order of cardinality, with the same order for the evaluation points. The resulting square matrix is upper triangular with diagonal entries one. Hence the spanning list is independent and its evaluation is an isomorphism. This proves Theorem~\ref{hf}.

\begin{proof}[Proof of Theorem~\ref{main}]
Use graph three-colorability, which is $\NP$-complete even on restricted graph classes \cite{GJS}. The map, bit counts and yes direction were proved in Chapter~\ref{slices}. If the graph is not three-colorable there are no full cliques by Lemma~\ref{params}. Since $k=2m+1$, Theorem~\ref{hf} gives
\[
               h_T(m+1)=1+e<1+e+u=r .
\]
Proposition~\ref{testprop} rules out border rank at most $r$. All minors in that proposition are taken for general matrices. The test therefore excludes limits even when none of the approximating arrays have symmetric slices.
\end{proof}

\section{What the computation detects}

Two features of the result will be useful. First, the deficit on no instances is exactly $u=6m+2$. This is a deficit in a Hilbert function. Proposition~\ref{testprop} only converts it into the strict inequality $\br(T)>r$. One cannot add $u$ to the rank lower bound on the basis of that proposition.

Second, on this particular family the single condition $h_T(m+1)\ge r$ is also sufficient. By \eqref{hfexact} it forces at least one full clique. Lemma~\ref{span} then provides the basis required in the yes proof. On general sections neither counting enough points nor checking the dimension in one degree gives such a basis by this reasoning.

The use of $d_0$ reflects the capacity of a monomial to hold $2d$ labels and the cost of one extra linear factor in \eqref{triangle}. We do not claim that $d_0$ is the least possible degree. At $m=1$ it gives degree two. Size two is then the largest proper support and needs no elimination, in agreement with the proof.

\section{How a lost direction reappears in the equations}

In degree one the ideal of minors has no contribution. On a no instance the evaluations on the empty and edge squares nevertheless have a kernel of dimension $u$ in degree one. This kernel consists of the linear functions of the parameter $q$. Indeed the span of those points is exactly $\ker(q:W\to U)$, so its annihilator is the pullback of $U^*$.

Theorem~\ref{hf} describes what happens to these $u$ dimensions. If $f$ is any such linear form and $A$ is any homogeneous polynomial of degree $d_0-1$, the product $Af$ vanishes on every point of the section. Evaluation in degree $d_0$ is injective, hence $Af\in I_T$. Writing $\mathfrak n=(t_1,\ldots,t_r)$, we have proved on no instances
\[
          \mathfrak n^{\,d_0-1} f\subset I_T
                      \quad\text{for every } f\in q^*(U^*).
\]
Thus one can identify explicitly the linear forms that vanish on the points but survive in the unsaturated degree-one quotient. Their disappearance after multiplication explains how the test detects a deficit even though the slice dimension itself is exactly the required threshold.

\chapter{What happens to a moving basis}\label{collision}

We give a second proof of the obstruction in Theorem~\ref{main}. It is useful for the quantitative result because it isolates the estimate that must hold for two nearby points. The only geometric closure fact used in the analytic proof is that the Zariski and Euclidean closures of a complex polynomial image agree. Indeed the image is constructible, and a constructible set contains a Zariski open dense subset of each irreducible component of its closure after removing the other components. Such an open subset is dense in the complex topology. See \cite{Landsberg,BL} for the tensor formulation. A separate argument below works directly with projective incidence.

\section{The slice map as a map to a Grassmannian}

Let $S=A\otimes B$ be a matrix space and $\Sigma=\Seg(\PP A\times\PP B)\subset\PP S$ its projective variety of rank-one matrices. Write $\Gr(r,S)$ for the space of $r$-dimensional linear subspaces of $S$. Let $\mathcal L_r$ be the subset consisting of spaces with a basis of rank-one matrices.

\begin{prop}\label{grass}
If $\dim C=r$ and the third flattening is injective with image $W$, then
\[
   \rankt(T)=r\iff W\in\mathcal L_r,\qquad
   \br(T)=r\iff W\in\overline{\mathcal L_r}.
\]
The closure assertion holds in the Zariski topology over an algebraically closed field and in the Euclidean topology over $\CC$.
\end{prop}
\begin{proof}
An exact $r$-term decomposition makes $W$ a subspace of the span of the $r$ first-pair matrices. The dimensions force equality and independence. The converse follows by expanding the slices in the basis.

On the open set of independent slices the map to $W$ is regular. In Pl\"ucker coordinates it is given by the maximal minors of the flattening. Intersecting a closure with that open set takes the closure there of the original set restricted to the open set. Continuity proves the forward implication for border rank.

For the reverse implication fix a projection $\pi:S\to K^r$ invertible on $W$. On the chart of subspaces $W'$ where $\pi$ is still invertible, lift the fixed columns $\pi(T_i)$ to $W'$ by $(\pi|_{W'})^{-1}$. These lifts vary regularly, as seen by writing $W'$ as a graph over a fixed complement of $\ker\pi$. They form a basis and recover $T_i$ at $W$. Spaces in $\mathcal L_r$ lift to rank-$r$ tensors. Continuity gives the converse.
\end{proof}

This is the full-slice case of the relation between tensor ranks and Grassmann secants studied in \cite{BL}. In particular we can follow the spaces themselves, without trying to choose bounded third factors.

\section{The limiting direction over the complex numbers}

Say that a point $p$ of the projective section $\PP W\cap\Sigma$ has zero tangent if the common kernel of the differentials of its equations in a projective affine chart is zero. The equations are the linear equations of the space and the two-rowed minors. On a chart with a pivot entry equal to one, the minors express every entry as the product of its pivot-column and pivot-row entries. Thus these are scheme equations there, even in positive characteristic.

\begin{lem}[Collision]\label{collisionlemma}
Suppose $W$ is a complex limit of spaces in $\mathcal L_r$. If every point of $\PP W\cap\Sigma$ has zero tangent, then that section has at least $r$ distinct points.
\end{lem}
\begin{proof}
Choose ordered rank-one bases in a convergent sequence of spaces $W_n$. Pass to a subsequence for which the $r$ projective points converge, using compactness of the product of projective spaces. Each limit belongs to $\PP W\cap\Sigma$ by the closed incidence relation.

Suppose two limits coincide at $p$. Normalize both sequences using a common nonzero pivot and call the resulting matrices $X_n,Y_n$, with limit $X$. Then
\[
               H_n=\frac{X_n-Y_n}{\|X_n-Y_n\|_F}
\]
is well defined and belongs to $W_n$. A subsequence converges to a norm-one matrix $H\in W$ with zero pivot entry. For a minor $F$, subtract its values at $X_n$ and $Y_n$. Expanding around $Y_n$ gives
\[
 0=dF_{Y_n}(H_n)+\|X_n-Y_n\|_F F(H_n)
\]
after division by the norm. Passing to the limit gives $dF_X(H)=0$. We have a nonzero common tangent vector in the normalized chart, a contradiction.
\end{proof}

\begin{prop}\label{booltangent}
Every point of the section in Proposition~\ref{points} has zero tangent in the full rank-one variety intersected with the slice space.
\end{prop}
\begin{proof}
Set the pivot $M_{00}=1$. In the full Segre chart write the matrix as $xy\trp$ with $x_0=y_0=1$. At $\bmat S$, write the infinitesimal factors as $z(S)+\epsilon h$ and $z(S)+\epsilon l$ with $\epsilon^2=0$ and $h_0=l_0=0$. The linear equations $M_{i0}=M_{0i}$ give $h_i=l_i$. Those giving $M_{ii}=M_{i0}$ yield
\[
                  (2\chi_S(i)-1)h_i=0 .
\]
All coefficients are units. Thus the two variations vanish. The row and column variations were independent at the start of the computation.
\end{proof}

On a no instance there are only $e+1<r$ points. Propositions~\ref{grass} and \ref{booltangent} with Lemma~\ref{collisionlemma} exclude border rank $r$. In the pencil of Chapter~\ref{intro}, the derivative of $-t^2$ at $t=0$ vanishes. This is precisely the step that prevents use of the lemma there.

\section{An algebraic collision argument}

The same collision lemma holds with Zariski closure over any algebraically closed field. We give the details because they also allow the finite-field application to be read without any assertions about complex limits.

\begin{lem}\label{algcollision}
If $W\in\overline{\mathcal L_r}$ in the Zariski topology, either its projective section contains $r$ distinct rank-one points or some point of the section admits a nonzero projective tangent vector.
\end{lem}
\begin{proof}
For $r=1$ this follows from closedness of $\Sigma$. For $r\ge2$ record, along with an $r$-plane $W$, an ordered list of points $p_i\in\Sigma\cap\PP W$ and, for each pair $i<j$, a projective line $L_{ij}\subset\PP W$ containing $p_i,p_j$. Allow repeated points. Require every minor restricted to $L_{ij}$ to vanish on the divisor $p_i+p_j$ of degree two.

These conditions are closed. Containment is expressed by the usual incidence equations. To see the last condition, choose a local frame for the two-dimensional vector space of the line. Each restricted minor is a binary quadratic. For a point $[a:b]$ the binary linear form $bX-aY$ vanishes there. The product of the two forms for $p_i,p_j$ is nonzero, including when the points agree. Vanishing on their divisor means proportionality to this product, with the zero quadratic allowed. This is the vanishing of the two-rowed minors of the two coefficient vectors. These local conditions agree on overlaps.

Projection to the Grassmannian of $W$ is closed since the auxiliary point spaces and line Grassmannians are projective \cite{Stacks}. The image contains $\mathcal L_r$ by taking basis points and their joining lines. It therefore contains $W$. If two marked points coincide, each minor on their recorded line vanishes to order at least two at that point. The direction of the line in $\PP W$ then gives a nonzero projective tangent to the intersection. The argument uses divisibility by a square and applies also in characteristic two.
\end{proof}

\chapter{Allowing finite schemes}\label{schemes}

A third way to track multiplicity is to allow a finite scheme of points in the Segre variety. This enlarges the class of allowed witnesses. We use the terminology in \cite{cactus,BBcactus}. The argument here requires just linear restriction to a finite scheme.

\section{The span convention}

Let $K$ be algebraically closed, $S=A\otimes B$ and
\[
      X=\Seg(\PP A\times\PP B\times\PP C)
                            \subset\PP(S\otimes C).
\]
For a finite subscheme $Z\subset X$ its length is the dimension of its ring of global functions. Its linear span is the common zero set of linear forms whose restrictions to $Z$ vanish as sections. This includes vanishing on infinitesimal directions. For example a double point along a smooth curve can span its tangent line.

For a nonzero tensor $T$ let $\crk(T)$ be the least length of such a $Z$ with $[T]\in\langle Z\rangle$. Write $\cK_s$ for the affine cone over the closure of the union of the spans of schemes of length at most $s$. Membership in $\cK_s$ means $\bcr(T)\le s$. Assign both ranks zero to the zero tensor. Reduced points recover the usual spans, so
\[
     \bcr(T)\le\br(T)\le\rankt(T),\qquad
     \bcr(T)\le\crk(T)\le\rankt(T).
\]
We need no comparison in the other direction between $\br$ and $\crk$.

\section{A restriction calculation}

Let $W$ be the image of the third flattening. For a finite $Z$ as above, let $L$ be the pullback of $\cO_{\PP S}(1)$ from projection to the first two factors followed by their Segre map. A line bundle on $Z$ has as many independent sections as the length of $Z$. Indeed each local Artinian component trivializes a rank-one locally free module, and global sections are a direct sum over the finitely many components.

\begin{lem}\label{restriction}
If $[T]\in\langle Z\rangle$, the kernel of the restriction map
\[
              S^*\longrightarrow H^0(Z,L)
\]
is contained in $W^\perp$. In particular $\dim W\le\operatorname{length} Z$.
\end{lem}
\begin{proof}
For $f$ in the kernel and each $\gamma\in C^*$ the product $f\otimes\gamma$ restricts to zero on $Z$. By the span hypothesis its value on $T$ is zero. This says $f$ kills every contraction of $T$ by $\gamma$. The rank of the restriction map is therefore at least $\dim W$, and its target has dimension $\operatorname{length} Z$.
\end{proof}

Taking closures, the flattening rank is also a lower bound for $\bcr$ since matrix rank bounds are closed.

\begin{thm}[Closed test for finite schemes]\label{cactest}
Let $\dim C=r$ and suppose the third flattening is injective. If $T\in\cK_r$ then $h_T(d)\ge r$ for every $d\ge1$.
\end{thm}
\begin{proof}
First work with $[T]\in\langle Z\rangle$ for length at most $r$. Lemma~\ref{restriction} forces length $r$ and equality of the kernel with $W^\perp$. The restriction map is onto. Choose $\ell\in S^*$ nonzero at every projected support point. Such a choice exists since the field is infinite and only finitely many hyperplanes are forbidden. Its restriction trivializes $L$, since a section nonvanishing at each residual point generates on each Artinian component.

Multiplication by $\ell^{d-1}$ carries $H^0(Z,L)$ isomorphically to $H^0(Z,L^d)$. Hence degree-$d$ polynomials on $S$ restrict onto a space of dimension $r$. This restriction kills all the two-rowed minors because the projected morphism factors through the two-factor Segre scheme. It also kills the ideal generated by $W^\perp$ by the kernel calculation. Lemma~\ref{coordinate} gives the desired bound.

Finally, restrict to the open set of independent slices. Inside that open set the span union is dense in its closure there. For each $d$ the polynomial condition from \eqref{mac} is closed on the full ambient tensor space and holds on this restricted union. It therefore holds at $T$. No assertion about the behavior of a projected limiting scheme is needed.
\end{proof}

Applying Theorem~\ref{hf} proves the complex decision assertion in Theorem~\ref{intro-ext}. In the yes case the lower bound on the flattening and the exact decomposition give equality of all four ranks. In the no case the exclusion of the largest closed set is sufficient for all of them.

\section{Finite sections without a support formula}

For later use we record precisely what follows when the intersection is finite and its tangents vanish. Let $\mathfrak n=(t_1,\ldots,t_r)$, and define the saturation
\[
        I^{\rm sat}=\bigcup_{j\ge0}(I:\mathfrak n^j).
\]
If $I$ is homogeneous, the quotient $I^{\rm sat}/I$ vanishes in large degree. Indeed the union stabilizes by the ascending chain condition, and a fixed power of $\mathfrak n$ kills the resulting finitely generated graded module.

\begin{prop}\label{finite}
Suppose the slices are independent and the projective section has exactly $b_0$ points with zero tangent at each point. Then $h_T(d)=b_0$ for all sufficiently large $d$. In particular $b_0<r$ excludes $T\in\cK_r$.
\end{prop}
\begin{proof}
Each local maximal ideal has zero cotangent space $\mathfrak m/\mathfrak m^2$, and thus vanishes by Nakayama's lemma \cite{Stacks}. The projective intersection is reduced. Consequently the saturated ideal of the restricted minors is the homogeneous ideal of these points. Explicitly, a homogeneous polynomial vanishing there is zero as a section on every coordinate chart of this reduced finite scheme. On the $i$th chart this places some $t_i$-power times the polynomial in $I_T$. A sufficiently high power of $\mathfrak n$ then carries it into $I_T$, proving the saturation assertion. This works with empty support as well.

For $b_0>0$ fix representatives of the points. For each one take a product of $b_0-1$ linear forms, one vanishing at each of the others and all nonzero at the chosen point. Powers of a linear form avoiding the set raise these products to any higher degree. Their evaluation matrix is invertible. Thus the quotient by the saturated ideal has dimension $b_0$ in every such degree. If $b_0=0$ the saturated ideal is the unit ideal. The large-degree equality with the unsaturated quotient and Theorem~\ref{cactest} finish the proof.
\end{proof}

The proof uses only the reducedness of the special section, without requiring smoothability of any scheme allowed in the definition of $\cK_r$. This distinction is important in using a computation inside the two-factor section to draw a conclusion about the three-factor cactus variety.

\chapter{Distance from the closed locus}\label{robust}

Closedness alone gives a positive distance for each no instance. For complexity purposes it matters how this distance varies with the graph size. We prove a uniform bound by controlling three operations separately. We invert the fixed slice basis, normalize rank-one points of a perturbed space, and rule out collisions after rounding. The estimates apply to every input graph, including colorable ones.

Use $\nn{\cdot}$ for the largest modulus of any entry of a vector, matrix or array. All perturbations in this chapter may be complex. With $T$ as in Chapter~\ref{slices} set
\begin{equation}\label{radii}
         \eta=\frac1{1000N^2},\qquad
         \delta=\frac1{10^5N^4}.
\end{equation}
Let $\nn{T'-T}\le\delta$ and denote the span of the slices of $T'$ by $W'$. There is no symmetry assumption on $T'$.

\section{Inverting the specified basis}

Write $T\alpha$ for the linear combination of slices with coefficient vector $\alpha$. Here the particular binary basis matters.

\begin{lem}\label{inverse}
For $L=\nn{T\alpha}$ one has
\[
                  \|\alpha\|_1\le 6N^2 L .
\]
The slices of $T'$ are independent. For every $X\in W'$ there is a $Y\in W$ with
\begin{equation}\label{near}
                     \nn{X-Y}\le(\eta/2)\nn X .
\end{equation}
\end{lem}
\begin{proof}
The edge coefficients have absolute sum at most $eL$, and the coefficient of the empty square is bounded by $(1+e)L$. In \eqref{qeq} each $|q_i|$ is at most $NL$. The selector gives $|\lambda(q)|\le2NL$, so \eqref{referencebasis} bounds the sum of the remaining absolute coefficients by
\[
             2NL+2\sum_{i\notin R}|q_i|
                     \le 2NL+2(N-1)NL=2N^2L .
\]
Using $1+2e\le N^2$ gives the asserted bound with room to spare.

Put $X=T'\alpha$, $Y=T\alpha$. Entrywise,
\[
 \nn{X-Y}\le\delta\|\alpha\|_1\le6N^2\delta L,
 \qquad \nn{X}\ge (1-6N^2\delta)L\ge L/2.
\]
This forces $\alpha=0$ if $X=0$, and $12N^2\delta\le\eta/2$ proves \eqref{near}.
\end{proof}

It follows that an equality between any two entries holding on $W$ holds on $X\in W'$ up to error $\eta\nn X$. This is a homogeneous estimate on the whole space. In particular it applies to the difference of arbitrarily close matrices. An absolute tolerance just for individual normalized matrices would be insufficient for the collision argument.

\section{The pivot cannot escape}

\begin{lem}\label{pivot}
A projective rank-one point of $W'$ has a representative $X=xy\trp$ with $x_0=y_0=1$, $\nn X\le2$, $\nn x,\nn y\le2$.
\end{lem}
\begin{proof}
Start with a representative for which $\nn x=\nn y=1$ and choose $i,j$ with $|x_i|=|y_j|=1$. The approximate diagonal identities at $i$ and $j$ imply
\[
                    |y_i-y_0|\le\eta,\qquad
                    |x_j-x_0|\le\eta .
\]
These remain valid when a chosen index is zero. Approximate symmetry gives $|x_j y_i|\ge1-\eta$ by comparison with $x_i y_j$. Hence
\[
          |x_0y_0|\ge |x_j y_i|-2\eta\ge1-3\eta .
\]
Both factors at zero are nonzero. Divide each by its zeroth coordinate. The norm of the product is now at most $(1-3\eta)^{-1}\le2$, and the factors occur as its zeroth column and row.
\end{proof}

\section{Rounding to an exact point}

\begin{lem}\label{round}
For $X=xy\trp$ as in Lemma~\ref{pivot} there is a unique zero-one column $z$, with $z_0=1$, such that
\[
                 \nn{x-z}\le12\eta,\qquad
                 \nn{y-z}\le14\eta.
\]
Moreover $zz\trp\in W$.
\end{lem}
\begin{proof}
The estimates on equal entries give
\[
       |x_i-y_i|\le2\eta,\qquad |x_iy_i-x_i|\le2\eta .
\]
Therefore $|x_i(x_i-1)|\le6\eta$. At least one of $|x_i|,|x_i-1|$ is at least $1/2$ by the triangle inequality. The other is at most $12\eta$. The two disks of this radius are disjoint, giving the first bound and uniqueness. The second bound follows by comparison with $x_i$.

Write $B=zz\trp$. Expanding the difference of products gives
\[
                 \nn{B-X}\le 12\eta\cdot2+14\eta=38\eta .
\]
By \eqref{near}, $B$ lies within $40\eta$ of a matrix of $W$. Use the original linear equations for $W$, reading $u_i$ in row zero and $v_{ij}$ in the upper triangle. Every equation has integer coefficients whose absolute sum is at most $N^2$. For the part equations, each $q_i$ has coefficient sum in absolute value at most $N$ and the two parts are disjoint. All other equations are zeros or equalities of entries. Thus each residual on $B$ is an integer of modulus at most $40N^2\eta<1$. All vanish.
\end{proof}

\section{No collisions, even infinitesimally}

\begin{prop}\label{robustinject}
Rounding induces an injection from the projective rank-one points of $W'$ to those of $W$. Every point of the projective section of $W'$ has zero tangent.
\end{prop}
\begin{proof}
Suppose $X=xy\trp$ and $\widetilde X=\widetilde x\widetilde y\trp$ are normalized and have the same rounded column $z$. Use $\Delta$ for the difference, first minus second, and put $D=\nn{\Delta X}$. Since $\Delta X\in W'$, approximate equality of row and column zero and approximate equality of diagonal and column zero give
\[
 \begin{aligned}
   |\Delta x_i-\Delta y_i|&\le\eta D,\\
   |(y_i-1)\Delta x_i+\widetilde x_i\Delta y_i|&\le\eta D.
 \end{aligned}
\]
Substituting the first estimate in the second yields
\[
             |(y_i-1+\widetilde x_i)\Delta x_i|\le3\eta D.
\]
The coefficient differs from $2z_i-1$ by at most $26\eta$. Its modulus is at least $1/2$, so $|\Delta x_i|\le6\eta D$ and $|\Delta y_i|\le7\eta D$. Expanding each entry now gives
\[
              D\le(2\cdot6+2\cdot7)\eta D=26\eta D .
\]
This forces $D=0$.

For the tangent assertion take a normalized infinitesimal variation $H=h y\trp+x l\trp\in W'$ with $h_0=l_0=0$. The pivot chart parametrizes every tangent in this way. With $D=\nn H$ the estimates for $H$ are
\[
         |h_i-l_i|\le\eta D,\qquad
         |(y_i-1)h_i+x_i l_i|\le\eta D .
\]
Now $y_i-1+x_i$ is within $26\eta$ of $2z_i-1$. The same two scalar bounds give $\nn h\le6\eta D$, $\nn l\le7\eta D$ and $D\le26\eta D$. Thus $H=0$.
\end{proof}

\section{The distance promise}

\begin{thm}\label{distbound}
On a no instance every tensor within the closed max-entry ball of radius $\delta$ around $T$ has border cactus rank greater than $r$. In particular
\[
    \frac{\dist_F(T,\cB_r)}{\|T\|_F}
      \ \ge\ \frac{\dist_F(T,\cK_r)}{\|T\|_F}
      \ \ge\ \frac{1}{4\cdot10^5N^5}.
\]
\end{thm}
\begin{proof}
The perturbed slices are independent. The new section has at most $1+e$ points by Proposition~\ref{robustinject}, with zero tangent at each. Proposition~\ref{finite} excludes $\cK_r$. The Frobenius norm dominates the max-entry norm, and \eqref{ones} gives $\|T\|_F<4N$. Also $\cB_r\subseteq\cK_r$.
\end{proof}

For $\cB_r$ alone the point injection already suffices. An exact sum inside the ball would give a rank-one basis there, which is impossible. The infimum of errors over exact sums equals the infimum over their Euclidean closure. Thus there is no need for an assumption that a best rank-$r$ approximation exists. This issue is central in low-rank tensor approximation \cite{dSL}.

Let $\gamma=(4\cdot10^5N^5)^{-1}$. A polynomial-time procedure computing either normalized distance to additive error $\gamma/4$ on these arrays would decide three-colorability by comparison with $\gamma/2$. The same separation applies to distance from real sums since the yes decompositions are rational. The gap is in the error of approximation at a fixed input threshold. It does not establish any constant factor of inapproximability for the integer-valued border rank.

\chapter{From solutions to factors and back}\label{recover}

\section{A rational certificate with small entries}

The yes decomposition can be written down without a general linear system solve. This also controls the sizes of explicit witnesses in the bit model.

\begin{thm}\label{factors}
Given a coloring, one can compute in polynomial time a decomposition
\[
       T=\sum_{j=1}^r z_j\otimes z_j\otimes (w_j/g),
       \quad z_j\in\{0,1\}^N,\quad w_j\in\ZZ^r,
       \quad \nn{w_j}\le 2N^2 ,
\]
where $g=k-2$. All terms can be indexed by the empty square, the edges and the $u$ full cliques of Lemma~\ref{span}.
\end{thm}
\begin{proof}
We expand the slices of $gT$ in this list. Each empty or edge slice simply takes coefficient $g$ in its own position.

Consider a transversal slice $D(F)$. Expand $-\chi_F$ as $\sum_{S} a_S\chi_S$ in the full-clique list. Initially take coefficient $-1$ on the baseline whose selector lies in $F$. Subtracting this signed baseline leaves zero selectors and a vector in each ordinary part that is zero or a difference of two coordinate vectors. In the basis of differences to the dummy, the sum of absolute coefficients is at most two per part. Each difference uses one changed clique and one baseline. Hence
\[
             \sum_S |a_S|\le1+8m,\qquad \sum_S a_S=-1.
\]
The second equality follows by summing the selector coordinates.

The matrix $\sum_S a_S\bmat S$ has the desired parameter $q=g\chi_F$ by \eqref{qclique}. Cancel its edge entries by adding the edge squares with coefficients
\[
                 b_{ij}=-\sum_{S\supset\{i,j\}}a_S .
\]
Each $|b_{ij}|\le1+8m$. Since every full clique uses exactly $\binom{k}{2}$ edges,
\[
                \sum_E b_{ij}=-\binom{k}{2}\sum_S a_S
                                =\binom{k}{2}.
\]
The $00$ entry after these two steps is $-1+\binom{k}{2}$. Add $1-\binom{k}{2}$ copies in the coefficient of the empty square. Now $c=0$, $v=0$ and $q=g\chi_F$, which identify $gD(F)$ uniquely. This last correction accounts for the free pivot of the binary construction.

All coefficients have absolute value at most $2N^2$. Collecting them by basis square gives the vectors $w_j$. The number of incidences examined and the integer bit sizes are polynomial in $m$.
\end{proof}

\section{Decoding an approximate decomposition}

Suppose a list of $s\le r$ triples gives
\[
       T'=\sum_{j=1}^s a_j\otimes b_j\otimes c_j,\qquad
                             \nn{T'-T}\le\delta .
\]
Independence of the slices of $T'$ gives $s=r$. More precisely the span of the $a_jb_j\trp$ contains $W'$ and has dimension at most $r$. Equality forces them to form a basis of $W'$. In particular there are no zero terms or repeated projective points.

\begin{prop}\label{decode}
From this list one obtains a proper coloring. If the graph is supplied with the tensor and the factor entries are rational complex numbers, the following procedure takes polynomial time in the input bit length.
\end{prop}
\begin{proof}
Normalize every $a_jb_j\trp$ at the $00$ entry. Lemma~\ref{pivot} assures that this division is legitimate. For each entry of column zero choose whichever of $0,1$ is nearer. Lemma~\ref{round} implies uniqueness, and Proposition~\ref{robustinject} gives $r$ distinct rounded points in $W$. At most $1+e$ of these encode the empty set or an edge. Every other one encodes a full clique. Choose any such support, read its selector, and read the colors in the active copy. Lemma~\ref{params} verifies all edges of $G$.

For rational complex input one may compare squared moduli, or just compare the real part of each normalized coordinate with $1/2$. Rational arithmetic for these products, quotients and comparisons uses polynomial bit length. Even verification of the residual promise by summing the products uses at most polynomial bit length, since the lengths of denominators add on multiplication. The graph check itself requires only the listed edges.
\end{proof}

This completes the proof of Theorem~\ref{intro-gap}. The implication for an arbitrary complex list is mathematical and does not assign unit cost to reading arbitrary complex numbers. A border rank decision alone supplies no list to the procedure.

\section{Consequences for search}

There are two useful formulations. First, given an explicit matrix subspace with the promise that a rank-one basis exists, consider the task of returning one. For the spaces constructed here a rational basis of polynomial description length always exists on the promise. Any rational rank-one basis decodes a coloring by the same normalization and rounding. The decoder only uses the matrices themselves. If a proposed basis fails a pivot or coloring check the algorithm may report failure.

In particular a total polynomial-time algorithm guaranteed correct just on these promised yes inputs would imply $\mathsf P=\NP$. Run it on the constructed instance, bound its runtime by the claimed polynomial and check the recovered coloring. A no graph can never produce a verified coloring. This relates the promise formulation of the rank-one basis problem in \cite{NSS} to the membership formulation used here.

Second, on the explicitly parametrized family, graph colorings and rational decompositions are polynomially interconvertible witnesses of existence. One may even permit the stated error in the reverse direction. These certificates prove membership in $\NP$ for the language indexed by the graphs. No bound for certificates of general border rank membership follows.

\chapter{Counting the section}\label{count}

The polynomial test gives an exact count in a degree controlled by the number of parts. This permits a complexity statement about the computation used to prove hardness. It also clarifies why the number of encodings is not a fixed multiple of the number of solutions in the main construction.

\section{What is being counted}

We use polynomial-time Turing reductions for functions in this chapter. The class $\sharpP$ counts accepting branches of polynomial-time nondeterministic machines. Write $c(G)$ for the number of proper colorings by three \emph{labelled} colors. This is the number of homomorphisms to the unlooped triangle and is $\sharpP$-complete by the graph homomorphism dichotomy of Dyer and Greenhill \cite{DG,DGcorr}. The triangle is connected, has no loops and is not bipartite.

There is an immediate application of Theorem~\ref{hf} without any selector. Make one part of three symbols per vertex of a graph of order $m\ge3$, with exactly the same compatibility rules on genuine colors as before. Use $k=m$. Full cliques now correspond bijectively to proper colorings. If the graph has fewer than three vertices one can compute the count directly. Thus
\[
    c(G)=h_T(1+\lceil(m-1)/2\rceil)-1-e .
\]
This is already a one-query reduction to the Hilbert function, or equivalently to the number of projective rank-one points. It says nothing about the yes rank of that tensor. The example of a triangle in Chapter~\ref{selector} illustrates the issue.

We next retain both the selector construction and the existence of a supplied rank decomposition. In particular the counting problem can remain hard even when an optimal decomposition is included with the query.

\section{The multiplicity of an inactive copy}

Let $D\ge1$ be an integer. Give every ordinary part $D$ distinct dummies, all forbidden by the corresponding active selector. A chosen dummy has no further constraint across parts. More generally, start from a pairwise constraint system $\mathcal I$ as in Proposition~\ref{generalspan}. For $J\subseteq[m]$ let $c_J$ be the number of assignments satisfying the constraints involving only variables in $J$. Set $c_\varnothing=1$ and $c=c_{[m]}$.

\begin{lem}\label{inactive}
With these rules the number $F(D)$ of full cliques is
\[
         F(D)=2c\,p(D),\qquad
         p(D)=\sum_{J\subseteq[m]} c_J D^{m-|J|}.
\]
In particular the coefficient of $D^m$ in $F(D)$ is $2c$.
\end{lem}
\begin{proof}
Choose the selector in two ways and a satisfying assignment in the active copy in $c$ ways. In the other copy let $J$ be exactly the positions carrying genuine symbols. This choice contributes $c_J$ assignments on $J$ and $D$ independent choices at each remaining variable. All pairs crossing the two copies are allowed. The leading term in the inactive polynomial comes only from $J=\varnothing$.
\end{proof}

For an ordinary graph with one dummy this gives
\[
       |\mathcal F|=2c(G)\sum_{J\subseteq[m]}c(G[J]).
\]
In particular dividing by a fixed factor depending only on $m$ would not in general recover the desired count. For instance on two vertices the inactive count is $16$ without an edge and $13$ with the edge. The lower coefficients depend on proper colorings of induced subgraphs.

\section{Queries with an exhibited basis}

\begin{thm}\label{countthm}
Computing $h_T(d)$ from a binary tensor and a degree, and counting the distinct projective rank-one points in the span of its slices, are $\sharpP$-hard under polynomial-time Turing reductions even under the following simultaneous promises.
\begin{enumerate}
\item The symmetric slices are independent, and the projective section is finite and reduced.
\item The third flattening rank equals ordinary rational rank. A decomposition attaining it may be supplied.
\item The degree is $m+1$ for a system of $m$ variables with two copies and one selector.
\end{enumerate}
On the graph-indexed family with the dummy multiplicity given in unary, the resulting counting function is $\sharpP$-complete under these reductions.
\end{thm}
\begin{proof}
Give each variable the three genuine colors and a fourth genuine symbol $\circ$. For every pair of different variables allow $(\circ,\circ)$ and forbid a pair with exactly one occurrence of $\circ$. On color pairs use the graph compatibility condition. For $m\ge1$ the number of satisfying assignments is
\[
                         c=c(G)+1 .
\]
Indeed selecting $\circ$ anywhere forces it everywhere. For $m=1$ the same count holds by direct inspection. This extra symbol is distinct from any dummy. It may occur in the active copy.

For $D=1,\ldots,m+1$ make the two-copy graph and the binary slices. Use the all-$\circ$ assignment in Proposition~\ref{generalspan} and the yes proof of Chapter~\ref{slices}. These give a rank-one basis and an optimal rational decomposition. If coordinates are needed, solve for each slice in that basis. An invertible square submatrix of the vectorized basis has order $r$ with zero-one entries. Its determinant and the Cramer numerators have absolute value at most $r!$ by expansion, hence polynomial bit length. Exact rational elimination suffices in polynomial time. The number of vertices in the enlarged compatibility graph is $O(m^2)$ since $D\le m+1$. The tensor and the list remain polynomial in size.

Write $e_D$ for the edge count in the query. Theorem~\ref{hf} and Proposition~\ref{points} give, for either oracle output $H_D$,
\[
                  H_D-1-e_D=F(D).
\]
Reducedness follows from Proposition~\ref{booltangent} and the local argument of Proposition~\ref{finite}. By Lemma~\ref{inactive} the $m$th forward difference gives
\[
      \sum_{i=0}^m(-1)^{m-i}\binom mi F(1+i)=2m!\,c .
\]
Indeed one difference lowers degree by one and multiplies the leading coefficient by the current degree. Divide by $2m!$ and subtract one. All arithmetic has polynomial bit length, since full selections are bounded in number by $2(4+D)^{2m}$ and the other quantities are at most of comparable bit length.

For the graph-indexed function, a certificate specifies the empty set, an ordered-by-index edge with its endpoints, or the selected vertices in part order of a full clique. Use distinct type codes, fixed-width symbol indices and unique zero padding, rejecting unused encodings. Verification is polynomial time in the graph and unary $D$. Each counted point has one accepting encoding. This proves membership for these structured inputs and completes the proof.
\end{proof}

The supplied basis contains only $r$ of the points. The calculation counts \emph{all} the points. It does not count decompositions up to permutation, and no membership claim in $\sharpP$ is made for the Hilbert function of unrestricted tensors.

\section{One query with the original three colors}\label{leaves}

The auxiliary genuine symbol and the varying dummy multiplicity in the preceding proof can both be eliminated. We give the stronger construction using ordinary simple graphs. It works with the exact array family of Theorem~\ref{main}.

\begin{lem}[Attaching leaves]\label{leaflemma}
Given a graph $G$ on $m\ge1$ vertices, let $G_t$ be obtained by attaching $t=m+1$ private leaves to each vertex. Put $M=m(1+t)$. From the single integer $h_{T(G_t)}(M+1)$, together with $G$, one can compute $c(G)$ in deterministic polynomial time.
\end{lem}
\begin{proof}
For a graph $H$ write $p_H$ for the number of inactive choices with one dummy, and let $e(H)$ denote the number of edges of its compatibility graph. In the active copy every added leaf has two choices, so $c(G_t)=2^{tm}c(G)$. In the inactive copy, when its parent is a genuine color a leaf has two colors and the dummy available. When the parent is a dummy it has all four symbols available. Thus
\[
         p_{G_t}=\sum_{J\subseteq[m]} c(G[J])\,
                              3^{t|J|}4^{t(m-|J|)} .
\]
The summand for $J=\varnothing$ is $4^{tm}$. Every other summand is divisible by $3^t$. Consequently
\begin{align*}
 H&=h_{T(G_t)}(M+1)-1-e(G_t)\\
  &=2\cdot2^{tm}c(G)p_{G_t}\\
  &\equiv 2\cdot2^{tm}4^{tm}c(G)\pmod {3^t}.
\end{align*}
The known multiplier is invertible modulo $3^t$. After multiplying by its modular inverse take the least nonnegative residue. Since $c(G)\le3^m<3^t$, this recovers the count exactly. All exponents and bit lengths are polynomial in the original input size, and the new graph has only $m(m+2)$ vertices. Any known coloring of $G$ extends immediately to $G_t$.
\end{proof}

\section{Enforcing a known coloring by an anchor triangle}

We need a family of graphs that always have an easily produced coloring, while counting their colorings remains hard. The classical result of Provan and Ball \cite{PB} on counting vertex covers of bipartite graphs supplies an entry point, since complements give independent sets. We include explicit reductions from three-color counting so the number of oracle queries can be tracked.

Write $i(H)$ for the number of independent vertex sets in a graph $H$, including the empty set.

\begin{lem}\label{anchor}
For every bipartite graph $H$ with a specified partition $L\sqcup R$ one can form a graph $J$ with a supplied coloring such that $c(J)=6i(H)$.
\end{lem}
\begin{proof}
Adjoin a triangle with ordered vertices $a,b,c$. Join every vertex of $L$ to $c$ and every vertex of $R$ to $b$. For each of the six colorings of the triangle, name the three colors by the triangle vertices. Left vertices can use $a,b$ and right vertices $a,c$. Along the original edges the only possible conflict is two copies of $a$. Hence the vertices colored $a$ form an independent set, and every independent set prescribes exactly one extension. The empty independent set gives a known coloring for any fixed labeling of the triangle.
\end{proof}

\begin{lem}\label{bipartite}
A single evaluation of $i(H)$ for an explicitly constructed bipartite graph $H$ suffices to recover the number of three-colorings of any given simple graph $G$. The construction and the recovery take polynomial time.
\end{lem}
\begin{proof}
First form a graph $Q$ with a triangle of choices at each of the $m$ vertices of $G$. For each edge of $G$ put an edge between the two choices of the same color for each of the three colors. An independent set has size at most $m$, and those of size $m$ correspond bijectively to proper colorings. Write $a_j$ for the number of independent sets of size $j$ in $Q$.

Replace each vertex of $Q$ by $3m+1$ independent twins, replacing each edge by the complete bipartite join between the two groups. For the resulting graph $Q'$ we have
\[
                i(Q')=\sum_{j=0}^m a_j B^j,
                     \qquad B=2^{3m+1}-1 .
\]
Indeed the groups used by an independent set form an independent set of $Q$, and each used group has $B$ nonempty subsets. Each digit $a_j$ is bounded by $2^{3m}<B$, so $\lfloor i(Q')/B^m\rfloor=a_m=c(G)$.

It remains to count independent sets of $Q'$ using a bipartite graph. Put $n=|V(Q')|$ and $h=n+1$. Use the vertices of $Q'$ on the left, without their original edges. On the right put $h$ private vertices per edge of $Q'$, each adjacent just to its two endpoints. For a set $S$ of left vertices let $b(S)$ count edges of $Q'$ with neither endpoint in $S$. Then
\[
                  i(H)=\sum_{S\subseteq V(Q')}2^{h b(S)} .
\]
Modulo $2^h$ only the vertex covers of $Q'$ survive. Their number equals $i(Q')$ by complementation, and is at most $2^n<2^h$. Recover it as the least nonnegative residue. The numbers of groups, twins, edges and right vertices in this construction are polynomial in $m$. Integer counts have at most one more bit than the number of vertices of the corresponding graph.
\end{proof}

\begin{thm}[Counting with a supplied optimum]\label{onecount}
For the original binary array of Theorem~\ref{main}, computing the specified stable Hilbert function value or counting projective rank-one points is $\sharpP$-hard even with an optimal rational decomposition supplied. From labelled three-color counting the reduction uses just one oracle query and polynomial-time postprocessing. As a function of the original graph alone, $G\mapsto h_{T(G)}(|V(G)|+1)$ is $\sharpP$-complete under polynomial-time Turing reductions.
\end{thm}
\begin{proof}
Form $H$ by Lemma~\ref{bipartite} and $J$ by Lemma~\ref{anchor}. Apply Lemma~\ref{leaflemma} to $J$, with the leaf count determined by the order of $J$. Extend the supplied coloring to the leaves and use Theorem~\ref{factors} to supply the decomposition. Query the Hilbert function in the specified degree or the point count, equal by Theorem~\ref{hf}. Recover $c(J)$ by the leaf congruence, divide by six to get $i(H)$ and apply the two integer extractions in Lemma~\ref{bipartite}. Membership for the graph-indexed function uses the same unique support encodings as in Theorem~\ref{countthm}.
\end{proof}

There is no contradiction between easy construction of one optimal basis on these queries and hardness of the count. Every query has a known feasible assignment at the anchor triangle stage. The coefficient of interest counts all such assignments, and the single basis only needs one.

\chapter{A section with one fewer slice}\label{signed}

For some applications it is convenient to remove the empty point. A single additional linear equation accomplishes this. We give the construction because it separates the effect of the common part sums from the scalar test on clique cardinalities and gives a second choice of integral coordinates.

\section{A scalar equation}

With $W$ as before set $W_0=W\cap\ker L$, where
\begin{equation}\label{L}
         L=2kc-(k+1)\sum_{i\in V}u_i+2\sum_E v_{ij}.
\end{equation}
Each edge occurs once in the last sum. By \eqref{qeq} we have
\[
        L=2k\left(c-\sum_Ev_{ij}\right)-(k+1)\sum_iq_i.
\]
In characteristic zero the edge coordinates and $q$ are now free, and
\begin{equation}\label{csigned}
        c=\sum_E v_{ij}+\frac{k+1}{2}\lambda(q).
\end{equation}
Thus $r_0=\dim W_0=e+u=r-1$.

Use the edge squares as before. With $v=0$ use every within-part difference $q=e_i-e_{\rho_P}$, and one final vector $q=2\chi_R$. Their pivot entries are zero on the differences and $k+1$ on the last vector. This is an integral list forming a basis over $\QQ$. Denote the resulting tensor by $T^0$. Since $k=2m+1$ in the graph reduction, one could also use $\chi_R$ with pivot $(k+1)/2$.

\begin{prop}\label{signedprop}
The array $T^0$ has independent symmetric slices and entries of absolute value at most $k+1$. If $G$ is colorable it has rational rank $r_0$. For every $d\ge d_0$ one has
\[
                    h_{T^0}(d)=e+|\mathcal F| .
\]
On a no instance $\bcr(T^0)>r_0$.
\end{prop}
\begin{proof}
On a normalized clique square of support size $s$, \eqref{L} becomes
\[
          2k-(k+1)s+2\binom s2=(s-2)(s-k).
\]
This cuts out the empty point and keeps the edge and full points. The quotient by the edge squares is still $U$ by \eqref{csigned}. Therefore Lemma~\ref{span} gives the yes decomposition.

For the Hilbert function, the pairing argument in Chapter~\ref{descent} applies with the new basis. For each $s<k$ multiply \eqref{L} by $P_{d-1}(S)$. The terms keeping the support unchanged are the pivot, the $s$ selected entries $u_i$ and the $\binom s2$ internal edges. Their total coefficient is $(s-2)(s-k)$. All other nonzero terms strictly enlarge the support. Descending on size, this time including zero, leaves just the edges and full cliques. Evaluation is again triangular with ones on the diagonal. Theorem~\ref{cactest} proves the no assertion.
\end{proof}

\section{Comparing the coordinates}

The construction gives an exact relation between the two slice spaces. The linear map
\[
          M\longmapsto M-\frac{L(M)}{2k}\bmat\varnothing
\]
is a projection onto $W_0$. It fixes the edge and full squares. The pivot square complements $W_0$ in $W$. A general linear map on the \emph{matrix space} need not preserve simple matrices, so this relation alone would not transport a border rank lower bound. The proof used the actual section equations.

The signed basis also gives small third factors. Using the same list of full cliques as in Lemma~\ref{span}, expand the negative of each nonedge slice parameter $q$ in that list. The selector entries have absolute sum at most two. After subtracting the two signed baselines each remaining genuine coordinate has absolute value at most four. Each within-part difference costs two indicators, so the coefficient sum in absolute value is at most $2+8a_0\le12N$. The edge corrections have the same bound entrywise. The pivot is then automatic by \eqref{csigned}. It follows that the signed yes decomposition has denominator $g$ and integer numerators of absolute value at most $12N$.

For the distance proof the signed basis obeys the same inverse estimate as Lemma~\ref{inverse}. The nonedge coefficients are the nonreference $q_i$ and half the selector sum. Their total absolute value is at most $N^2 L'$ for $L'$ the max-entry norm of the matrix. The additional residual \eqref{L} has integer coefficients of absolute sum at most $4N^2$, and $4N^2\cdot40\eta<1$. All other estimates in Chapter~\ref{robust} persist. The squared Frobenius norm in these coordinates is
\[
            9e+6(a_0-k)+(k+1)^2+12k ,
\]
which is less than $16N^2$ for $N=8m+3$, $m\ge1$. Thus the same absolute and relative separation estimates hold with threshold $r_0$.

\section{The characteristic obstruction}

For the binary space, \eqref{qclique} in characteristic $p$ can give zero at a proper clique of size $2+p$. For the signed construction \eqref{L} can likewise vanish at extra support sizes. Worse, if $p$ divides $k-2$, the full points lose their $q$ contribution. For example, in characteristic three and $k=5$ the full clique indicators have multiplier zero. A proof uniform in all graph sizes must account for these effects. Chapter~\ref{ordered} changes the edge matrices themselves.

\chapter{Ordered edges in arbitrary characteristic}\label{ordered}

\section{Keeping the full points away from the edges}

Take the graph of Chapter~\ref{selector} over an algebraically closed field $K$. Choose $t\in K^\times$ of multiplicative order greater than $k$, allowing infinite order. Order the vertices consecutively by parts, with parts numbered $1,\ldots,k$. The order within each part is immaterial. For adjacent vertices define
\[
 b_{ij}=\begin{cases}t&i<j,\\t^{-1}&i>j,\end{cases}
 \qquad
 D_i=1-(h-1)t^{-1}-(k-h)t\quad(i\in P_h).
\]
Thus $b_{ij}$ and $b_{ji}$ need not agree. The weight $b_{ij}$ is used in row $i$. The matrix itself will be symmetric.

Define a space $W_t$ of symmetric matrices indexed by $\{0\}\sqcup V$. Off-diagonal entries on $V$ are zero on nonedges. Put $l_i=M_{0i}$ and impose
\begin{equation}\label{ordered1}
              \sum_{i\in P_h}l_i=M_{00}
                               \quad(1\le h\le k),
\end{equation}
\begin{equation}\label{ordered2}
              M_{ii}=D_i l_i+\sum_{j\sim i} b_{ij} M_{ij}
                                \quad(i\in V).
\end{equation}
The free data are $l\in U$ and the $e$ edge entries. In particular the dimension is $r_0=e+u$. Take a basis with individual unit edge parameters and, with edges zero, the transversal basis of $U$. Write $T_t$ for this tensor.

Each edge matrix $i<j$ is
\begin{equation}\label{atinfinity}
                  t^{-1}(te_i+e_j)(te_i+e_j)\trp .
\end{equation}
In particular these points all have $M_{00}=0$. On the other hand each full-clique square $\bmat S$ satisfies \eqref{ordered1}. For a selected vertex in part $h$ there are exactly $h-1$ earlier and $k-h$ later selected neighbors. Equation~\eqref{ordered2} holds by the definition of $D_i$. Unselected rows vanish. The $l$-coordinates of full squares are their ordinary indicators, with no factor of $2-k$. Thus a coloring gives a basis by Lemma~\ref{span} and \eqref{atinfinity} in every characteristic.

\section{Classifying the points at infinity}

\begin{prop}\label{ordpts}
The projective rank-one points of $W_t$ are precisely the edge points in \eqref{atinfinity} and the full-clique squares.
\end{prop}
\begin{proof}
Write a point as $zz\trp$ up to a projective scalar. The nonzero coordinates in $V$ form a clique. If $z_0\ne0$, normalize it to one. Every part has sum one by \eqref{ordered1} and can have at most one nonzero coordinate by the nonedge equations. Thus each part supplies exactly one coordinate and it equals one.

Suppose $z_0=0$. List the nonzero coordinates in order as $w_1,\ldots,w_s$. There is at least one and $s\le k$. Dividing the selected diagonal equations by these nonzero coordinates gives
\begin{equation}\label{rec}
          w_i=t^{-1}\sum_{j<i}w_j+t\sum_{j>i}w_j .
\end{equation}
Size one is impossible. Subtract the equation at $i+1$ from that at $i$. One obtains
\[
          (1+t^{-1})w_i=(1+t)w_{i+1}.
\]
Since $t$ has order greater than $k\ge3$, $1+t\ne0$, including in characteristic two. Thus $w_{i+1}=t^{-1}w_i$. Substitution into the first equation of \eqref{rec} gives
\[
                 1=\sum_{j=0}^{s-2}t^{-j}.
\]
If $s>2$, subtracting one and summing a geometric progression gives $t^{s-2}=1$, contrary to the order assumption. Hence $s=2$, and the ratio identifies \eqref{atinfinity}.
\end{proof}

\section{Tangent directions at the edge points}

\begin{lem}\label{ordtangent}
The projective tangent to $\PP W_t\cap\Sigma$ vanishes at every edge point, in all characteristics.
\end{lem}
\begin{proof}
Fix $i<j$ and take $z=te_i+e_j$. Normalize at $M_{jj}=1$. In the full Segre chart the two vectors have coordinate $j$ equal to one. Symmetry of the matrix identifies those vectors over the dual numbers by comparison of row and column $j$. A tangent therefore has the form
\[
      (z+\epsilon v)(z+\epsilon v)\trp,\qquad
                   v_j=0,\quad\epsilon^2=0.
\]
In \eqref{ordered1} for the part of $j$, the coefficient of $\epsilon$ on the left is $v_0$ and on the right is zero. Thus $v_0=0$.

For $s\in V\setminus\{i,j\}$, if $s$ misses an adjacency to either endpoint the corresponding nonedge equation forces $v_s=0$. If it is adjacent to both, \eqref{ordered2} at $s$ gives
\[
                       0=(b_{si}t+b_{sj})v_s .
\]
The coefficient is $t(t+1)$ for $s<i$, $1+t$ for $i<s<j$ and $1+t^{-1}$ for $s>j$. None vanishes. Finally the equation at $j$ has zero variation on the left and $t^{-1}v_i$ on the right. Hence $v_i=0$. No step cancels a factor of two.
\end{proof}

At a full point the pivot at zero can be set to one. Every unselected coordinate has zero variation by its nonedge with the chosen vertex in the same part. The part sum then forces the remaining variation in that part to vanish. Thus all the projective points are reduced.

\begin{cor}\label{orderhard}
For a noncolorable graph the tensor $T_t$ has border cactus rank greater than $r_0$. For a colorable graph its ordinary rank is $r_0$.
\end{cor}
\begin{proof}
In the no case the $e$ edge points are the entire section, and Proposition~\ref{finite} applies. The yes basis was constructed after \eqref{atinfinity}.
\end{proof}

Taking $t=2$ gives another characteristic-zero construction. In positive characteristic an element of large order may require a field extension. We now remove the extension from the input alphabet.

\chapter{Returning to the prime field}\label{prime}

\section{A small extension}

Fix a prime $p$. Let $s$ be the least positive integer with $p^s-1>k$ and put $L=\FF_{p^s}$. Then
\[
                   p^s\le p(k+1),\qquad
                   s=O_p(\log(k+1)).
\]
The bound follows from minimality and includes $s=1$. The cyclic group $L^\times$ contains an element of order greater than $k$ \cite{Conrad}. One can find the extension and the element deterministically in polynomial time for fixed $p$. Enumerate monic polynomials of degree $s$ and test irreducibility by trial division by monic polynomials of degrees through $\lfloor s/2\rfloor$. Finite fields have irreducibles of each positive degree. Both lists have size polynomial in $k$. After constructing $L$ by a quotient, enumerate nonzero elements and test the first $k$ positive powers of each. A generator passes this test, though a generator is not required.

\section{The trace tensor}

View the array $T_t$ as the coefficients of a trilinear form $F$ on $L^N\times L^N\times L^{r_0}$ in the chosen bases. Restrict the scalars of each argument to $\FF_p$ and form
\[
           F_{\rm tr}(x,y,z)=\Tr_{L/\FF_p}(F(x,y,z)).
\]
Output its array in polynomial bases of $L$ over $\FF_p$ and the threshold $R=sr_0$. In detail, for a basis $\omega_1,\ldots,\omega_s$ the entry at the three paired indices $(i,a),(j,b),(h,c)$ is
\[
              \Tr_{L/\FF_p}
                   (\omega_a\omega_b\omega_c (T_t)_{ijh}) .
\]
This can be computed as the trace of a multiplication matrix. The shape is $sN\times sN\times sr_0$. Symmetry in the first two arguments is preserved. The number of entries and the cost of all the field operations are polynomial in the graph input size.

\begin{lem}\label{tracelemma}
Over $K=\overline{\FF}_p$ the displayed form is equivalent under independent invertible changes of bases to the direct sum of the $s$ conjugate forms $F^{(\sigma)}$ indexed by embeddings $\sigma:L\to K$.
\end{lem}
\begin{proof}
Finite fields are perfect, so the defining irreducible polynomial splits into $s$ distinct linear factors over $K$. The Chinese remainder theorem gives
\[
                   L\otimes_{\FF_p} K\simeq\prod_\sigma K .
\]
Under this isomorphism multiplication is componentwise, and the trace of multiplication is the sum of the component values. Scalar extension commutes with the matrix trace. Apply the isomorphism to each argument of the multilinear form. Terms with coordinates in different components vanish and the remaining terms are precisely the conjugate forms. This works even when $p$ divides $s$. In that case the trace of the unit is zero, but the sum of the component coordinate functions is still a nonzero linear functional.
\end{proof}

\section{Why the blocks cannot hide a no instance}

We use a property special to full-slice thresholds and finite sections. Border rank additivity for general direct sums would be an invalid assumption \cite{Schonhage}.

\begin{lem}[Diagonal blocks]\label{block}
Let $W_i\subset A_i\otimes B_i$ and place $W=\bigoplus_i W_i$ in the diagonal blocks of $(\bigoplus_i A_i)\otimes(\bigoplus_i B_i)$. The rank-one points of $\PP W$ are the disjoint union of the rank-one points of the individual projective spaces. If every within-block projective section has zero tangent at its points then so does the combined section.
\end{lem}
\begin{proof}
Matrix rank adds across diagonal blocks. A rank-one matrix must therefore be supported on just one block. At $xy\trp$ in block $i$ both factors are supported in that block. Every affine Segre tangent has form $hy\trp+xl\trp$. All diagonal blocks other than $i$ of such a tangent vanish automatically. If the tangent belongs to $W$, its off-diagonal blocks vanish as well. What remains lies in $W_i$ and is a within-block tangent. Its projective class is zero under the hypothesis.
\end{proof}

\begin{thm}\label{primeconclusion}
For each fixed prime $p$, deciding $\br_{\overline{\FF}_p}\le R$ on explicitly given three-way arrays over $\FF_p$ is $\NP$-hard. The same assertion holds for ordinary rank, cactus rank and border cactus rank over the algebraic closure. The output has $R$ independent symmetric slices.
\end{thm}
\begin{proof}
After the changes in Lemma~\ref{tracelemma} the third slices span the direct sum of the conjugate spaces $W_{\sigma(t)}$ in diagonal blocks. Independence in each block gives flattening rank $sr_0$. The orders of the ratios $\sigma(t)$ are unchanged. In a yes instance concatenating the decompositions in the blocks gives rank at most $sr_0$, and the flattening gives the matching lower bound for every rank in question.

In a no instance Lemma~\ref{block} and the ordered-edge calculations give exactly $se<sr_0$ rank-one points with zero tangent. Proposition~\ref{finite} excludes border cactus rank at most $sr_0$. The construction is over the prime field and the reasoning about decompositions is over its algebraic closure.
\end{proof}

This completes Theorem~\ref{intro-ext}. Over a fixed finite field viewed only as a set of rational points every subset of an affine space of rational points is closed in the induced Zariski topology. The field extension in the definition of the decision problem is therefore substantive. The proof has supplied a prime-field array without requiring the factorization in a yes instance to descend to that field.

\chapter{Positive definite slices and cubic format}\label{cube}

The main construction is rectangular and has many more slices than matrix rows. We spell out two ways of normalizing it. The first keeps the matrix size and gives a known nonsingular element. The second changes the format to a cube and identifies one particular orbit closure.

\section{A supplied positive definite element}

A tensor is concise if the three contractions from the dual factor spaces are all injective. Independence of the third slices is part of Theorem~\ref{main}. To understand the other two contractions, consider the following matrix in $W$,
\[
            H=\bmat\varnothing+\sum_{\{i,j\}\in E}\bmat{\{i,j\}} .
\]
Here we use the real coordinates of the binary construction, so positive definiteness has its usual real meaning.

\begin{prop}\label{spd}
The matrix $H$ is positive definite on every instance. It can be written down with the graph, independently of any coloring. In particular the rectangular tensors are concise. There is also a polynomial-time reduction on integral tensors in which the first slice itself is positive definite and all the other slices are binary.
\end{prop}
\begin{proof}
For a real column $x$ one has
\[
             x\trp Hx=x_0^2+\sum_{\{i,j\}\in E}(x_0+x_i+x_j)^2.
\]
A kernel vector must have $x_0=0$ and $x_i=-x_j$ along every edge. The join between the two ordinary copies makes the ordinary subgraph connected, and each selector has a genuine neighbor. Further, any two genuine symbols, one in each copy, form a triangle with $\sigma_1$. Alternation of signs around this triangle forces all coordinates to vanish.

Thus $H$ is nonsingular also over $\CC$. A kernel vector of the first or second contraction would annihilate $H$ on the corresponding side, which proves concision. Replacing the empty slice by $H$ is an invertible change of third basis with integral inverse. Its entries grow by at most $1+e$. It preserves the rank decision since invertible factor maps preserve the sum set and its closure.
\end{proof}

A positive definite element in the span gives no information by itself about the required rank-one basis. It is possible here to supply even a large independent list of positive semidefinite rank-one elements in advance. The empty and edge squares give $r-u$ of them. In the yes case that very list extends to a basis, and in the no case it already lists every projective rank-one point. Thus completing this specified list inside the given matrix space is itself $\NP$-hard. Asking for a basis of real positive semidefinite rank-one matrices has the same yes and no answers.

\section{A normalized rational matrix space}

Left multiplication of each slice by $H^{-1}$ produces a space containing the identity. The inverse is rational of polynomial bit size by the determinant bound on minors of a matrix with entries at most $1+e$. This transformation preserves unrestricted tensor ranks and their border versions as an invertible linear map on one factor. If $H$ was the first slice then the first slice becomes exactly the identity.

There is a tradeoff in this normalization. The matrices $H^{-1}M$ need not be symmetric in the standard coordinates. They satisfy $(H^{-1}M)\trp H=H(H^{-1}M)$, so are self-adjoint with respect to the displayed positive form. The resulting tensors still have $r$ slices and matrix size $N<r$. In particular a criterion for a concise $n\times n\times n$ tensor with an invertible slice at threshold $n$ cannot be applied just by changing this basis.

\section{The unit-tensor orbit closure}

Let
\[
     U_n=\sum_{i=1}^n e_i\otimes e_i\otimes e_i,\qquad
     V_n=\overline{\GL_n(\CC)^3\cdot U_n}.
\]
Here $U_n$ is the diagonal tensor, distinct from the part-sum space $U$ of Chapter~\ref{selector}. Consider the polynomial map on triples of square matrices
\begin{equation}\label{phi}
  \Phi_n(A,B,C)=\sum_{j=1}^n A_j\otimes B_j\otimes C_j ,
\end{equation}
with subscripts denoting columns. Its image is the set of tensors of rank at most $n$, by allowing zero columns. The invertible triples are dense, and their image is the specified orbit. Continuity therefore gives
\[
                 V_n=\cB_n\ \text{ in format }n\times n\times n .
\]
This standard description also appears in \cite{BILPS}. Each coordinate of $\Phi_n$ is a sum of $n$ triple products with coefficient one.

\begin{thm}\label{unit}
Membership in $V_n$ is $\NP$-hard on binary input. The inputs can be chosen symmetric in the first two factors, with third flattening rank $n$. On negative inputs of the reduction the normalized Frobenius distance to $V_n$ is at least $(4\cdot10^5n^5)^{-1}$.
\end{thm}
\begin{proof}
Take $n=r$. There is room to embed the first two factors since $r-N=e-k+1\ge0$, using $e\ge16m^2$ from the join. Use coordinate inclusions and pad with zeros. Denote the padded tensor by $P$. In the yes case padding each term gives membership. In the no case coordinate projection onto the first $N$ coordinates in each of the first two factors maps every sum of $n$ terms to a sum of at most $n$ terms. By continuity it maps $V_n$ into the smaller-format $\cB_r$. Projection is a Frobenius contraction and $\|P\|_F=\|T\|_F$. Apply Theorem~\ref{distbound} and $N\le n$. Third-slice independence is unchanged.
\end{proof}

This is membership in a specific family of orbit closures, with the orbit representative fixed by the dimension. The padded arrays have first and second flattening ranks exactly $N$ by Proposition~\ref{spd}. They lie outside the concise open set in the cube. The distinction matters for comparison with minimal border rank in the concise setting \cite{JLP,JJ}.

\section{Padding and equations}

For a padded no instance, take the polynomial from Chapter~\ref{test} that separates the smaller-format tensor. Compose with the coordinate projection above. The resulting rational polynomial vanishes on $V_n$ and is nonzero on $P$. Its existence follows without any algorithm for computing the relevant minor efficiently.

More generally, if a tensor in the cube has its first two factors in the indicated coordinate subspaces, the projection argument gives equivalence of membership in the two border rank loci at threshold $n$. The inverse operations used here are genuine maps on individual factors, which is why the argument works without controlling the behavior of limiting bases.

\chapter{How large must separating equations be?}\label{equations}

The complexity consequence in this chapter is conditional. It specializes the algebraic natural proofs argument of Bl\"aser, Ikenmeyer, Lysikov, Pandey and Schreyer \cite[Theorem 8.13 and Lemma 8.14]{BILPS}. The special features here are the particular orbit closure, the binary points, and their quantitative distance from that closure. For the broader connection between arithmetic circuit lower bounds and efficient tests on coefficients see \cite{FSV}.

\section{The model and the quantifiers}

A rational separator for $P\notin V_n$ is a polynomial $f$ in $n^3$ variables with coefficients in $\QQ$ such that
\[
                    f|_{V_n}=0,\qquad f(P)\ne0 .
\]
Measure complexity by binary description length of a division-free arithmetic circuit with gates for addition, subtraction and multiplication. This includes wire indices and binary encodings of all rational constants. Fan-in is at most two. In particular long constants count towards the bound, while a circuit may produce integers much larger than any of its input constants.

For a language $L$, write $L\in\exists\BPP$ if some language $B\in\BPP$ and polynomial $p$ satisfy
\[
       x\in L\iff\text{there exists }w,\quad
                   |w|\le p(|x|),\quad (x,w)\in B .
\]
The bounded-error algorithm is a decider for the predicate on every pair. The existential quantifier is outside that predicate.

\begin{thm}[Conditional circuit consequence]\label{circuits}
Assume $\coNP\not\subseteq\exists\BPP$. For every polynomial bound $s(n)$ there are infinitely many $n$ admitting a padded no instance $P$ from Theorem~\ref{unit} such that every rational separator for $P$ from $V_n$ has circuit description length greater than $s(n)$. These $P$ satisfy the distance bound of Theorem~\ref{unit}.
\end{thm}

\section{A test with controlled bit complexity}

The relevant predicate on a candidate circuit consists of the two tests
\begin{equation}\label{pit}
            f\circ\Phi_n\equiv0,\qquad f(P)\ne0 .
\end{equation}
The identity is equivalent to vanishing on $V_n$ by \eqref{phi}. The evaluation test is a nonidentity test for a constant circuit. Neither requires a bound on the formal degree provided that one measures bit costs correctly.

\begin{lem}\label{pitlem}
The predicate \eqref{pit} is in $\BPP$ for rational circuits as specified, with input including $P$ explicitly.
\end{lem}
\begin{proof}
Check syntax, including denominators, deterministically. Composing with \eqref{phi} increases the description length polynomially. Replace each gate by an integer numerator circuit and a nonzero constant denominator circuit. For sums use the common product denominator, and for products multiply numerators and denominators separately. Reuse previously built gates. Thus the new circuit descriptions have polynomial length, though the integers they represent may be large. It suffices to test integer numerator circuits for identity.

Take an upper bound $h\ge2$ on the description length of one such circuit, including all its inputs. Its total degree is at most $2^h$, by induction in the gate order. Evaluate the variables independently and uniformly at integers in $[1,2^{h+4}]$. The polynomial identity estimate of Schwartz and Zippel \cite{Schwartz,Zippel} bounds the probability of a zero evaluation for a nonzero polynomial by $1/16$. This follows also by induction on variables, regarding a polynomial as univariate in the last variable, bounding the probability that its leading coefficient vanishes and then counting roots.

The resulting integer has absolute bit length at most $(h+6)2^h$. To see this, start from inputs of at most $h+5$ bits and bound each new gate by twice the largest preceding bit length, allowing an extra initial bit for the zero and sign conventions. A nonzero integer of that length has at most $(h+6)2^h$ distinct prime factors.

Instead of computing the integer, evaluate modulo an independent uniform integer $M$ in $[1,2^{4h+16}]$. Conditional on a nonzero integer value, with probability $\Omega(1/h)$ the modulus is a prime that does not divide it. This follows from the prime number theorem \cite{Apostol}, subtracting the displayed upper bound on prime factors. One may enlarge the repetition constant for bounded $h$, or decide the finitely many small circuits directly. The algorithm need not test primality. Any nonzero residue proves nonidentity, including for composite moduli. Every modular computation uses polynomially many bits.

Repeating independently $O(h)$ times with a sufficiently large constant gives error below $1/8$ for each circuit, with no error on the zero polynomial. Complement the outcome where the predicate asks for identity. The union bound gives bounded error for \eqref{pit}.
\end{proof}

\section{The existential witness}

\begin{proof}[Proof of Theorem~\ref{circuits}]
Suppose a polynomial $s$ bounds the minimum separator length for every padded no input at all sufficiently large $n$. For a graph compute $P$ by the reduction. Its dimension is polynomially bounded in graph size and grows with $m$. On a no graph a description of length at most $s(n)$ passes \eqref{pit}, and on a yes graph no description can pass since $P\in V_n$. The finitely many smaller graph orders can be handled by direct coloring tests. Lemma~\ref{pitlem} places non-three-colorability in $\exists\BPP$. This class is closed under deterministic polynomial-time many-one reductions by composition of the predicate with the reduction. Since non-three-colorability is $\coNP$-complete, the assumed containment failure is contradicted.

The separators quantified over exist by the construction at the end of Chapter~\ref{cube}. The distance estimate is uniform across the negative inputs.
\end{proof}

\section{What the conditional result leaves open}

The conclusion concerns separation of an outside point from the entire variety. A single polynomial can vanish on the variety and detect many other points while missing the particular outside point. The theorem gives no lower bound for computing that polynomial. Nor does it specify a polynomial-time constructible sequence of hard outside points. It asserts the existence of points among the outputs of a polynomial-time reduction from no graphs.

The proof also depends on the cost of describing constants. With arbitrary complex constants of unit cost a short circuit need not be a short binary witness. The conditional statement does not use such a model. All unconditional decision and distance statements precede this complexity assumption and are independent of it.

\chapter{Sparsity and the size of the rank gap}\label{limits}

\section{A uniform upper bound on rank}

There is a simple decomposition for every graph at a slightly larger threshold. It gives an upper limit on the kind of approximation hardness one could obtain from these arrays.

\begin{prop}\label{upper}
For every graph the binary tensor of Theorem~\ref{main} satisfies
\[
         r\le \br(T)\le\rankt_{\QQ}(T)\le r+k-1=r+2m .
\]
The upper bound uses binary equal first factors and can be computed in polynomial time without a coloring.
\end{prop}
\begin{proof}
Keep the empty square and the edge squares. Add the $a_0$ singleton squares $\bmat{\{i\}}$ for $i\in V$. Their span contains every transversal slice since
\begin{equation}\label{singletons}
            D(F)=\sum_{i\in F}\bmat{\{i\}}-k\bmat\varnothing .
\end{equation}
This is checked in row zero, on the diagonal and at the pivot. Thus all slices lie in the span of $1+e+a_0=r+k-1$ simple matrices. Expanding the tensor as in Chapter~\ref{slices} proves the bound. Individual singleton squares lie outside $W$, which is permitted once more than $r$ terms are available.
\end{proof}

On negative inputs we consequently have
\[
      1<\frac{\br(T)}{r}\le 1+\frac{2m}{r}
                       \le 1+\frac{1}{8m}.
\]
Here $r\ge16m^2$ follows from the join. Thus these instances cannot supply a fixed multiplicative no gap above the chosen threshold as $m$ grows. In particular, even a large deficit in the number of rank-one points in the section can coexist with a small relative increase in the number of terms needed to contain the slice space.

For the signed section the same list of matrices gives $1+e+a_0=r_0+k$ terms. Indeed every required edge-free matrix with entries $u_i$ and pivot $c$ has the expression
\[
              \sum_i u_i\bmat{\{i\}}
                         +\left(c-\sum_i u_i\right)\bmat\varnothing.
\]
This proves the corresponding vanishing relative gap there also.

\section{An almost uniformly sparse slice list}

The average number of nonzero entries per slice in the binary family is bounded by an absolute constant by \eqref{ones} and $r\ge16m^2$. It is possible to concentrate all growth of the slice supports into a single slice.

\begin{prop}\label{sparse}
The binary decision theorem holds with at most nine nonzero entries in each slice except for one slice with $3k$ ones. In the specific slice space $W$ every generating list must have a slice with at least $k$ nonzero entries.
\end{prop}
\begin{proof}
Retain the empty and edge squares and $D(R)$. For each $i\notin R$ let $\rho$ be the reference vertex of its part and choose a neighbor $j$ of $\rho$. The graph has no isolated vertices and $j\ne i$ since $i,\rho$ are in one part. Make a symmetric binary matrix $H_i$ from the data
\[
     c=0,\qquad u_i=u_j=1,\qquad v_{\rho j}=1
\]
with all other $u$ and $v$ zero. It has eight ones. In the notation of \eqref{qeq} we have $q=e_i-e_\rho$. These differences together with $\chi_R$ form a basis of $U$. The remaining matrices span the kernel of $q$. This is another binary basis of exactly $W$, computable without a coloring.

Two lists of the same size forming bases of the same space differ by an invertible third-factor transformation. This preserves rank and border rank, and preserves the Hilbert function by the coordinate change. The yes decomposition still has binary equal first factors since the same rank-one basis can be used. The perturbation constants established for the original list do not follow from basis invariance alone.

For the lower bound choose any generating list. Some member must have $\lambda(q)\ne0$. In every part at least one vertex then has nonzero $q_i$, so at least $k$ vertices have this property. For each such $i$, row $i$ has a nonzero entry by \eqref{entries} and \eqref{qeq}. This requires at least $k$ nonzero matrix entries.
\end{proof}

\section{A bound independent of the chosen basis}

The rounding proof also has an intrinsic form. Give the matrix space the Frobenius inner product and denote by $\Pi_W$ the orthogonal projector onto $W$. Write $\|\cdot\|_{\rm op}$ for the induced operator norm on linear maps of this matrix space.

\begin{prop}\label{grassgap}
If $G$ is not colorable and $W''$ is an $r$-dimensional matrix space with
\[
           \|\Pi_{W''}-\Pi_W\|_{\rm op}
                         \le \frac{1}{2000N^3},
\]
then $W''\notin\overline{\mathcal L_r}$. In fact a tensor with any basis of $W''$ as third slices has border cactus rank greater than $r$.
\end{prop}
\begin{proof}
For $X\in W''$ take $Y=\Pi_W X$. Then
\[
 \begin{aligned}
 \nn{X-Y}&\le\|(\Pi_{W''}-\Pi_W)X\|_F\\
          &\le(2000N^3)^{-1}\|X\|_F\\
          &\le(2000N^2)^{-1}\nn X .
 \end{aligned}
\]
This is \eqref{near}. The proofs from Lemma~\ref{pivot} through Proposition~\ref{robustinject} use only this estimate. Proposition~\ref{finite} applies, and Proposition~\ref{grass} gives the assertion about the closure.
\end{proof}

Thus the geometric exclusion persists under motions of the plane itself. The conditioning estimate in Chapter~\ref{robust} converts the particular input coordinates of the reduction to such control on matrices in the moved plane.

\chapter{A general bound for the test degree}\label{generaldegree}

For a finite projective section we can replace the eventual assertion of Proposition~\ref{finite} by a uniform degree bound. This gives a finite degree for the ordered-edge and trace constructions without another reduction of monomials. It also measures what is gained by the special support calculation for the binary section.

\section{Quadrics with finite base scheme}

Let $R=K[t_1,\ldots,t_r]$ over an algebraically closed field. Suppose $I$ is generated by homogeneous quadrics and $Z=\operatorname{Proj}(R/I)$ is finite, possibly empty. Write $\ell(Z)$ for its length, including local multiplicities.

\begin{prop}\label{completebound}
Under these hypotheses
\[
        \dim_K(R/I)_d=\ell(Z)\quad\text{for every } d\ge r+1,
                   \qquad \ell(Z)\le 2^{r-1}.
\]
\end{prop}

\begin{proof}
We first place $Z$ inside a projective complete intersection. Choose $r-1$ quadrics $F_1,\ldots,F_{r-1}$ in $I_2$, here meaning the degree-two vector space of $I$, with finite common projective zero set. To make the choice successively, at each step consider every positive-dimensional irreducible component of the current zero set. It cannot lie in the common base set of $I_2$ by finiteness. Quadrics vanishing identically on the component form a proper linear subspace of $I_2$. Avoid the finite union of these proper subspaces. The largest positive dimension decreases by at least one at each step, so $r-1$ choices suffice. If there are no positive-dimensional components at a stage there is no avoidance condition. For $r=1$ the list is empty.

Take a linear form $l$ avoiding all points of the resulting finite scheme $Y$. The $r$ forms $F_1,\ldots,F_{r-1},l$ have no common projective zero, hence their affine common zero set is just the origin. They are a homogeneous system of parameters. The polynomial ring localized at its homogeneous maximal ideal is Cohen--Macaulay, as is seen from the regular sequence of the variables. The parameter criterion \cite[Tag 02JN]{Stacks} makes the displayed system a regular sequence there, hence also in the graded ring. For the last implication, a nonzero homogeneous class killed by a homogeneous multiplier remains nonzero on this localization. An element with nonzero constant term cannot kill that class, by its lowest-degree component.

Put $A=R/(F_1,\ldots,F_{r-1})$. Quotienting by a homogeneous nonzerodivisor of degree two multiplies the Hilbert series by $1-z^2$, by the exact multiplication sequence. Thus
\[
          \sum_{j\ge0}\dim A_j\,z^j
             =\frac{(1-z^2)^{r-1}}{(1-z)^r}
             =\frac{(1+z)^{r-1}}{1-z}.
\]
In degrees at least $r-1$ the dimension is $2^{r-1}$. Multiplication by $l$ is injective and hence an isomorphism from each such degree to the next. The direct limit of the degree spaces under this multiplication is the degree-zero part $B=(A[l^{-1}])_0$. Equivalently $B$ is the affine algebra of $Y$ on the chart $l\ne0$, which contains all of $Y$. The maps
\[
               A_j\longrightarrow B,\qquad a\longmapsto a/l^j
\]
are isomorphisms for $j\ge r-1$.

Choose quadratic generators $G_i$ of $I$. The affine algebra of $Z$ in this chart is $B/J$ with $J$ generated by the classes of $G_i/l^2$. For $d\ge r+1$, both $A_d$ and $A_{d-2}$ identify with $B$. Under these identifications the sum of the images of multiplication by the $G_i$ from $A_{d-2}$ to $A_d$ is precisely $J$. Thus $(R/I)_d$ identifies with $B/J$. Its dimension is the length of $Z$, at most $\dim B=2^{r-1}$. This also handles the case $J=B$.
\end{proof}

\section{Consequences for the constructions}

For the ordered-edge tensor on a no instance the result with $r_0$ variables gives
\[
                  h_{T_t}(r_0+1)=e .
\]
After trace descent the same argument gives dimension $se$ in degree $sr_0+1$ over the algebraic closure. The rank of the coefficient matrix with prime-field entries is unchanged by field extension. Thus a violating minor exists already over the prime field. The degree bound here only concerns the coefficient variables of the slice combination.

For the binary family $r$ grows quadratically in $m$. The general bound gives degree of order $m^2$ while the support computation works in degree $m+1$. The distinction is substantial even for the number of columns. With $r$ variables the degree-$r+1$ count is $\binom{2r}{r+1}$, whereas the degree-$m+1$ count is $\binom{r+m}{m+1}$. Both can be much larger than the input.

Finally, if a section is finite but nonreduced, Proposition~\ref{completebound} extracts its length. The linear pencil of Chapter~\ref{intro} has length two. The argument would give no exclusion at threshold two, as required. When the length is at least the threshold the necessary condition in this degree passes, and questions about which points or schemes span the subspace still remain.

\chapter{Small instances and reproducible checks}\label{examples}

We give exact examples in both coordinate systems and describe finite checks of the construction. The proof for arbitrary graphs does not use computational evidence.

\section{One vertex}

Take $m=1$. Each copy consists of one ordinary part, so $k=3$, $a_0=10$, $N=11$, $e=30$ and $u=8$. The join contributes $16$ edges and the selectors contribute $14$. Every full clique has one selector, one of three colors in its active copy, and one of four choices in the other. Hence there are $24$ full cliques.

In the binary space the threshold is $39$ and
\[
                    h_T(1)=39,\qquad h_T(2)=55 .
\]
There are $780$ quadratic monomials in $39$ variables, so the degree-two matrix of minors has rank $725$. In the signed space the corresponding dimensions are $38$ and $54$, and the matrix has rank $\binom{39}{2}-54=687$.

For a direct view of the yes basis, label the copies $A,B$ and choose color one. The two baselines in the order of coordinates $(A,B,\sigma)$ are
\[
               (1,*,\sigma_1),\qquad (*,1,\sigma_2).
\]
Change the second symbol in the first triple to each color, and the first symbol in the second triple to each color. This gives the eight promised cliques. The coordinate difference at $A$ from dummy to color three is the difference between the indicators of $(3,1,\sigma_2)$ and $(*,1,\sigma_2)$. It can be formed regardless of the chosen active color in the first baseline.

For a transversal $F$ that is itself one of these cliques, $g=1$ and the decomposition of the transversal slice takes the particularly short form
\[
         D(F)=-\bmat F+\sum_{\{i,j\}\subset F}\bmat{\{i,j\}}
                                      -2\bmat\varnothing .
\]
Indeed each selected vertex appears twice in the pair sum. The off-diagonal entries on $V$ cancel and the pivot is $-1+3-2=0$. The general procedure also covers a reference transversal that fails to be a clique.

\section{Four vertices on opposite sides}

Let $G_-=K_4$ and $G_+=K_4$ with one edge removed. Both have $N=35$, $k=9$, $u=26$ and $g=7$. The complete graph has no proper three-coloring. For $G_+$ the ends of the missing edge have the same color, and the other two vertices have the two remaining colors in either order. Thus $c(G_+)=6$.

With $D$ dummies the inactive polynomial for $G_+$ is
\[
                D^4+12D^3+39D^2+36D+6.
\]
For sets of size two there are five edges with six colorings each and one nonedge with nine. For size three there are two triangles with six colorings each and two paths with twelve each. At $D=1$ the value is $94$, so the number of full cliques is $2\cdot6\cdot94=1128$.

\begin{center}
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity & $G_-$ & $G_+$\\
\midrule
Edges of $A_G$ &468&474\\
Full cliques &0&1128\\
Binary threshold $r$ &495&501\\
Binary $h_T(5)$ &469&1603\\
Signed threshold $r_0$ &494&500\\
Signed $h_{T^0}(5)$ &468&1602\\
\bottomrule
\end{tabular}
\end{center}
In the no case this proves $\br(T)\ge496$. Proposition~\ref{upper} gives $\rankt_{\QQ}(T)\le503$. The calculation leaves the exact rank within that interval open. The yes array has rank and border rank exactly $501$. Its threshold is higher because deleting a graph edge restores six allowed compatibility edges.

\section{Enumerating the supports}

Each ordinary part has five choices if omission is allowed. The selector part has three. Thus both examples have $3\cdot5^8=1\,171\,875$ partial transversals to examine. Discard those containing a forbidden pair. The counts of remaining supports by size are as follows.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
Size & $G_-$ & $G_+$\\
\midrule
0&1&1\\
1&34&34\\
2&468&474\\
3&3380&3524\\
4&13926&15249\\
5&33346&39322\\
6&45172&59236\\
7&31640&48344\\
8&8833&17452\\
9&0&1128\\
\midrule
Total&136800&184764\\
\bottomrule
\end{tabular}
\end{center}

For each support one may independently initialize $q_i$ to one on the support and zero elsewhere. Subtract one from both endpoint entries of each selected edge. Retain the support if all part sums agree. This gives exactly the $469$ and $1603$ binary points. Imposing \eqref{L} also removes the empty support.

The unreduced binary degree-five matrix for $G_-$ would have $\binom{499}{5}=252\,692\,240\,724$ columns. Enumeration of supports is a check of the triangular calculation. It avoids constructing that matrix, so it gives no independent raw elimination at that size.

\section{Finite checks and their limits}

The following are recipes for checks with exact arithmetic. The prime used for sparse rank tests was $1\,000\,003$. In each elimination step keep a normalized row for each pivot monomial or matrix coordinate and cancel that pivot from later rows modulo the prime.

\paragraph{Small raw quotients.}
For each graph on $k$ singleton parts, with $k=3,4,5$, form the binary slices directly. List all two-rowed minors, expand the two products in each, multiply by each monomial of degree $d_0-2$, and eliminate on the monomials of degree $d_0$. The $8+64+1024=1096$ results gave
\[
                 1+e+\one_{\{\text{graph complete}\}}
\]
for the quotient dimension. The true selector construction for one vertex gave $55$. The signed construction gave $54$. As a control, the tangent pencil gave dimension two in degrees two through nine.

\paragraph{Tangent and span tests.}
Vectorize the slices. At a supported point $zz\trp$ append the $2(N-1)$ columns obtained by vectorizing
\[
                    e_i z\trp,\quad z e_i\trp,\qquad i\ne0 .
\]
Independence of this enlarged list checks zero tangent in the unrestricted rank-one chart. It held at all $469$ binary points for $G_-$ and at ten sampled full points for $G_+$. The spans of all binary points had dimensions $469$ and $501$ respectively. The signed list similarly gave dimensions $468$ and $500$. A nonzero modular minor certifies a nonzero integer minor. A vanishing modular minor alone would give no such conclusion about characteristic zero.

\paragraph{Graph and coefficient tests.}
On the $1099$ labelled simple graphs of orders one through five, partition into three independent sets and the active-copy test agreed, giving $1032$ yes cases. On the $74$ colorable graphs through order four, integral reconstruction of the scaled slices in Theorem~\ref{factors} and pivot rounding after small rational perturbations were checked. For the counting test one can enumerate inactive assignments at $D=1,\ldots,m+1$, with and without the planted symbol $\circ$, and compare the last forward difference with the directly enumerated number of genuine assignments times $2m!$. This gave agreement on all $75$ graphs through order four.

For the single-query reduction the congruence in Lemma~\ref{leaflemma} was checked on all $1099$ graphs through order five by summing over the original assignments, with direct enumeration of leaf assignments through order two. The tests of Lemmas~\ref{anchor} and \ref{bipartite} included $86$ bipartite graphs with all triangle colorings enumerated, $75$ checks of the vertex-cover congruence, and the digit extraction on the $11$ graphs through order three.

\paragraph{Finite fields.}
The ordered equations were also checked over fields of orders $5,7,8,9$. In orders eight and nine take the polynomial bases defined by $X^3+X+1$ over $\FF_2$ and $X^2+1$ over $\FF_3$. A generator of the multiplicative group is used for $t$. Enumerate the solutions of \eqref{rec} with $w_1=1$ and all entries nonzero for $1\le s\le\min(5,|K|-2)$ in the test field $K$. Exactly the support of size two admitted a solution, unique with this normalization. The tangent equations at the ordered edge points passed $624$ tests on graphs with singleton parts. For the trace calculation one can compare the diagonal sum of the multiplication matrix for $c\omega_a\omega_b\omega_d$ with the sum of its Frobenius conjugates, running over every coefficient $c$ and every basis triple. These two calculations agreed in all four fields.

These small checks address indexing, signs, repetitions in the minor relations and the free pivot correction. The degree argument, tangent estimates and convergence claims in the proofs are uniform and do not depend on extrapolation from examples.

\chapter{Context and scope}\label{context}

\section{Three different decisions}

The use of approximation in algebraic complexity goes back to work on fast matrix multiplication, including Bini, Capovani, Romani and Lotti \cite{Bini} and Sch\"onhage \cite{Schonhage}. Questions about how high an order of approximation is needed in a degeneration were studied by Lehmkuhl and Lickteig \cite{LL}. For decision complexity it is useful to separate three questions about a rational input $T$ and a threshold $s$.

\begin{enumerate}
\item Is $T$ in the image of the sum-of-$s$-terms map?
\item Is $T$ in the closure of that image?
\item What is the distance of $T$ to that closure?
\end{enumerate}
An exact decomposition resolves the first question positively, whereas a sequence may resolve the second positively even if the answer to the first is negative. A polynomial that vanishes on the image and is nonzero at $T$ gives a negative answer to both, without in general providing a useful numerical lower bound for the third.

H{\aa}stad \cite{Hastad} proved hardness results for ordinary tensor rank, including $\NP$-hardness over the rationals. Hillar and Lim \cite{HL} studied the complexity of a broad range of tensor problems. Shitov \cite{Shitov} and Schaefer and \v Stefankovi\v c \cite{SS} related exact tensor rank to polynomial-system feasibility. Such reductions must represent witnesses by actual decompositions. A reduction to the second question must in addition exclude limits in no instances. The pencil in Chapter~\ref{intro} shows the logical difference even at a flattening threshold of two.

One can also ask for the codimension of the common zero set of the bilinear forms represented by a list of matrices. This gives the geometric rank decision setting of Shitov \cite{ShitovGR}. In our construction the relevant locus lives in the \emph{space of linear combinations} of the matrices. We impose the rank-one minors on this combination and compute the degree pieces of the resulting ring. The variables and the invariant being tested are different.

\section{The specific closure question}

Bl\"aser, Ikenmeyer, Lysikov, Pandey and Schreyer explicitly discuss the then unknown complexity of tensor border rank in \cite[Section 1]{BILPS}. Their study of variety membership and algebraic natural proofs explains why even a decision lower bound for this particular family of varieties is of interest. See also Ikenmeyer \cite[slide 21]{IPAM} and Bl\"aser \cite[slide 23]{Simons}. Theorem~\ref{main} supplies an $\NP$-hardness result for the complex decision question in the bit model. A deterministic polynomial-time decision algorithm would imply $\mathsf P=\NP$.

There are several nearby closure problems. Bl\"aser, Ikenmeyer, Jindal and Lysikov \cite{BIJL} study generalized matrix completion, including border completion rank of matrices of linear forms. Their parameter space and allowed completions are specific to that problem. In the present setting all array entries are specified. The deforming objects are sums of simple three-way tensors. Similarly, hardness of orbit closure membership when both the acting instance and the target can vary would still leave open the restriction to the one diagonal orbit representative in each dimension. Chapter~\ref{cube} gives that restriction directly.

Gurvits \cite{Gurvits} and Nakatsukasa, Soma and Uschmajew \cite{NSS} discuss problems concerning matrix spaces with rank-one generators. A matrix space can be given with such a generating list, merely promised to have one, or presented with no promise. The distinction matters here. In the first setting, for an $r$-dimensional space one may select a basis by linear algebra. Chapter~\ref{recover} gives a search consequence in the second setting, and Chapter~\ref{collision} concerns the geometric closure of the third setting's yes locus.

\section{The role of the section ring}

Grassmann secants replace a point of a tensor product by a space of slices \cite{BL}. Border apolarity gives a much broader framework for keeping track of graded information under degeneration \cite{BB}. The extension to border cactus decompositions in \cite{BBcactus} allows arbitrary finite schemes. Our necessary condition only uses the elementary evaluation and restriction maps available at the full third flattening threshold. In particular there is no need to select a component of a multigraded Hilbert scheme.

It is worth locating the determinantal test with respect to the distinction between secant and cactus varieties. The matrix $\mathcal M_d$ has entries quadratic in the input, and Chapter~\ref{schemes} proves its rank condition throughout the full-slice part of the cactus locus. Thus the test here deliberately excludes points from that larger locus. It cannot separate a full-slice point of $\cK_r$ from $\cB_r$. For the geometry of limitations on determinantal tests see Buczy\'nski \cite{cactus}. For nonlinear determinantal equations capable of distinguishing secant and cactus behavior in other situations see Dole\v z\'alek and Micha\l ek \cite{DM}.

In the cube, the geometry of concise tensors of minimal border rank has additional structure \cite{JLP}. Jagie\l\l a and Jelisiejew \cite{JJ} study the relation between unrestricted and concise secant problems via unrestrictions. The existence of a lift to another format would still leave a computational question about finding such a lift uniformly. Our cube reduction uses the explicit padded point and makes no claim of hardness on the concise locus in that cube.

\section{Upper bounds and the direction of reduction}

Let $\operatorname{APS}$ denote approximate polynomial satisfiability, namely deciding whether the origin belongs to the Zariski closure over an algebraic closure of the image of a given polynomial map. Guo, Saxena and Sinhababu \cite{GSS} give a polynomial-space upper bound for this problem. There is an elementary reduction from border rank membership to this decision problem.

\begin{prop}\label{aps}
For explicitly listed rational tensors, complex border rank thresholding reduces in deterministic polynomial time to $\operatorname{APS}$ on rational polynomials of degree at most three. The analogous assertion holds for prime-field inputs over the algebraic closure.
\end{prop}
\begin{proof}
Let the format be $a\times b\times c$ and the threshold $s$. If $s$ is at least the minimum of $ab,bc,ac$, the answer is yes by expanding in the coordinate vectors of two factors. This caps the number of summands needed even if $s$ was encoded in binary. For smaller $s$ form the coordinate polynomials
\[
             f_{ijk}=\sum_{h=1}^s X_{ih}Y_{jh}Z_{kh}-T_{ijk}.
\]
These have polynomial total description length. Their map is a translate of the sum map. Thus zero belongs to the image closure exactly in the required case.

For rational data the use of an algebraic closure of $\QQ$ instead of $\CC$ does not change the answer. In any degree the equations vanishing on the image are the kernel of the linear substitution map $f\mapsto f\circ\Phi$ for the relevant sum parametrization. This kernel is defined over the coefficient field by linear algebra. If a complex equation witnesses nonmembership, a rational basis element of the kernel in the same degree bound witnesses it. The converse is immediate. The same reasoning works under algebraically closed extensions in positive characteristic.
\end{proof}

As a conditional update on upper bounds, the 2026 preprints of Balaji, Shirmohammadi, Tavenas and Worrell \cite{BSTW} and of Agarwal, Hari, Pandey and Shukla \cite{AHPS} report counting-hierarchy upper bounds for approximate polynomial satisfiability, following the work of Andrews, Garg and Schost \cite{AGS} on Hilbert's Nullstellensatz. If the stated rational-input bounds hold, Proposition~\ref{aps} places the rational-input complex border rank problem in the counting hierarchy. The finite-field statement of \cite{BSTW} similarly gives that upper bound for the problem in Theorem~\ref{primeconclusion}. The characteristic-zero reduction to the existential theory of the reals reported in \cite{BSTW} would also apply here.

These consequences concern upper bounds only. Hardness of general approximate polynomial satisfiability does not pass through Proposition~\ref{aps} in the direction needed for Theorem~\ref{main}. The graph construction proves hardness for this special sum map independently of these preprints.

\section{Fixed thresholds}

For clarity, at fixed order three and fixed threshold there is an elementary polynomial-time upper bound in the bit model. For general results on bounded-degree equations at fixed border rank see Draisma and Kuttler \cite{DK}.

\begin{prop}\label{fixed}
For each fixed $s$ there is a deterministic polynomial-time algorithm deciding complex border rank at most $s$ for explicitly given rational three-way arrays.
\end{prop}
\begin{proof}
Check all three flattening ranks. If one exceeds $s$, reject. Otherwise in each factor choose a basis over $\QQ$ for the span of all its fibers, of size at most $s$. Tensoring the coordinate projections onto these three subspaces leaves the tensor unchanged since each projection separately fixes it. Use a basis and a left inverse in each factor to compress and then re-embed. Linear maps on individual factors preserve the upper bound on border rank, so the compressed tensor has the same border rank. The rational bases and inverses can be found by polynomial-time elimination with polynomial bit lengths.

After padding one only needs membership in the fixed format $s\times s\times s$. Its rank-$\le s$ closure is defined by finitely many rational equations. Indeed the kernel of polynomial substitution by the sum parametrization is an ideal in a polynomial ring over $\QQ$, hence finitely generated, and scalar extension gives the complex kernel degree by degree. The generators may be fixed once for this $s$, or computed by elimination from the graph of the parametrization. Evaluating a fixed list of fixed-degree polynomials takes polynomial bit time.
\end{proof}

The dependence on $s$ in this proof is uncontrolled. It provides no uniform polynomial bound for the family of thresholds used in Theorem~\ref{main}.

\section{Remaining questions}

The reduction leaves three natural problems. The first is the complexity of membership on the concise part of the diagonal orbit closure in cubic format. The second is the possibility of a fixed relative gap in the rank threshold. Proposition~\ref{upper} shows that one would have to change the reduction or exploit a different normalization to obtain such a gap. The third is the general certificate complexity of positive instances. Our exact rational witnesses are available on the constructed family. They do not imply polynomial-size certificates for membership of an arbitrary rational point of a secant variety.

\bigskip
\noindent\textbf{Preparation of the manuscript.}
OpenAI Codex was used for mathematical development, proof checking, literature searches and drafting. Python was used for the finite checks described in Chapter~\ref{examples}. The arguments are given in the text and do not rely on a computer algebra calculation.

\clearpage
\phantomsection
\addcontentsline{toc}{chapter}{Bibliography}
\begingroup
\small
\raggedright

\endgroup
\end{document}